\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=139mm,textheight=218mm,centering,headsep=6mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,65,91}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Haozun Huang},
  pdftitle={Terminal spectra, quantitative non-axisymmetry and one-sided regularity for the three-dimensional Navier--Stokes equations},
  pdfkeywords={Navier-Stokes equations, temporal Type I, local weak L3,
  terminal frequency spectra, quantitative non-axisymmetry,
  axisymmetric flow with swirl, one-sided inward radial velocity,
  backward uniqueness, terminal trace analytic rigidity}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\esssup}{ess\,sup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\zref}[1]{\href{https://doi.org/10.5281/zenodo.#1}{doi:10.5281/zenodo.#1}}
\title[Terminal spectra and one-sided regularity]{Terminal spectra, quantitative non-axisymmetry and one-sided regularity for the three-dimensional Navier--Stokes equations}
\author{Haozun Huang}
\date{23 December 2026 \quad Version 1.0.0}
\thanks{ORCID \href{https://orcid.org/0009-0001-3656-0400}{0009-0001-3656-0400}.
\enspace\href{https://github.com/u5n}{github.com/u5n}.}
\newcommand{\om}{\omega}
\newcommand{\Gam}{\Gamma}
\newcommand{\Om}{\Omega}
\newcommand{\wk}[1]{L^{#1,\infty}}

\begin{document}
\begin{abstract}
At an interior singularity of the unforced three-dimensional
Navier--Stokes equations, the local temporal Type I bound forces the energy of the
terminal trace in every sufficiently small ball centered there to
be comparable to its radius. Under this hypothesis or a local weak $L^3$ bound,
a bounded window of dyadic frequencies carries critical mass at
every small scale through the terminal time. At every sufficiently
late time, both the cube of the local $L^3$ norm and the square of
the local $\dot H^{1/2}$ seminorm grow at least logarithmically in
the reciprocal of the time to blow-up. We prove quantitative non-axisymmetry
on each small parabolic cylinder, allowing the axis to vary with
scale. For axisymmetric flows with swirl, a one-sided regularity
criterion requires only a uniform weak $L^3$ bound of arbitrary size
on the inward radial velocity. Finally, analytic rigidity of terminal
traces excludes the corrected Buckmaster--Coiculescu--Li inlet along
bounded scales with vanishing rescaled force and work.
\end{abstract}
\maketitle
\section{The terminal slice and the rotation group}

How much of a singularity can one detect from a single velocity
field at the final time? Energy in a ball and energy in a band of
frequencies both detect the singular point under either of two
local bounds. Symmetry is more delicate. A quantitative test on a
backward cylinder can use the evolution of angular momentum. On the
final slice, the geometry of nearby concentration points matters.

We normalize viscosity to one and place the point at $(0,0)$. Write
$Q_r(x)=B_r(x)\times(-r^2,0)$, with the center suppressed at the origin.
Unless forcing is indicated, the equations in $Q_{R_0}$ are
\begin{equation}\label{ns}
 (\partial_t-\Delta)u+\diver(u\otimes u)+\nabla p=0,\qquad
 \diver u=0 .
\end{equation}
We work with suitable weak solutions, with $u\in L^\infty_t L^2_x
\cap L^2_t H^1_x$ and $p\in L^{3/2}_{t,x}$. The local energy inequality
is the distributional inequality obtained by pairing the equation with
$u$ and retaining $|\nabla u|^2$ on the left. A regular point admits a
backward cylinder of essential boundedness. All cylinders below are interior.

For Theorems~\ref{mainA} and~\ref{mainB} we use two alternative hypotheses.
All time suprema of measurable representatives are essential suprema.
\begin{align}
 \sup_{t<0}\sqrt{-t}\,\norm{u(t)}_{L^\infty(B_{R_0})}&\le M ,
 \tag{T}\label{T}\\
 \sup_{t<0}\norm{u(t)}_{\wk{3}(B_{R_0})}&\le M .
 \tag{W}\label{W}
\end{align}
Here $-R_0^2<t<0$, and the weak norm is
$\sup_{\alpha>0}\alpha|\{|u|>\alpha\}|^{1/3}$. Fix one radial
$\varphi\in C^\infty_c(\{1/2\le|\xi|\le2\})$ with
$\sum_{i\in\Z}\varphi(2^{-i}\xi)=1$ off zero. Define $P_i$ by
the multiplier $\varphi(2^{-i}\xi)$. Take $\chi$ smooth with compact
support in the inner ball and equal to one near the origin, and
extend $z=\chi u$ by zero.
We use the weakly continuous local $L^2$ representative, with
$z(0)=\chi b$ for terminal velocity $b$. In estimates depending only
on $M$, the first admissible scale may depend on the outer cylinder,
the solution norms there and the cutoffs.

\subsection{The terminal spectrum}
\begin{main}[Terminal spectra]\label{mainA}
Under either \eqref{T} or \eqref{W}, $u$ has a strong local $L^2$
trace $b$ at zero. If the origin is singular then
\begin{equation}\label{mass}
 c(M)r\le\int_{B_r}|b|^2\le C(M)r
\end{equation}
at every sufficiently small radius. There exist $J<\infty$ and
$\eta>0$ such that for all large $j$, $r=2^{-j}$, $-\eta r^2\le t\le0$
and $1\le p\le\infty$,
\begin{equation}\label{window}
 c_p\le\max_{|i-j|\le J}
 2^{(3/p-1)i}\norm{P_i z(t)}_{L^p(B_r)}\le C_p .
\end{equation}
The window parameters and constants can be chosen in terms of $M$,
the multiplier and $p$ alone, with $J,\eta$ independent of $p$.
One index realizes the lower estimates for all $p$. In every fixed
small ball and at every sufficiently late negative time,
\begin{equation}\label{loglower}
 \min\left\{\int_{B_R}|u(t)|^3,\ \norm{u(t)}_{H^{1/2}(B_R)}^2\right\}
 \gtrsim\log(1/|t|).
\end{equation}
At a singular point under \eqref{W}, for $1\le p\le\infty$,
we have in addition
\begin{align}
 \sup_{t}\norm{P_j z(t)}_{L^p(\R^3)}&\lesssim_p 2^{(1-3/p)j}
 \quad(j\ge1),\label{allp}\\
 \norm{z(-r^2)-z(0)}_2^2&\asymp
 \int_{-r^2}^0\norm{\nabla z}^2_2\dd t\asymp r .
 \label{rates}
\end{align}
The supremum in \eqref{allp} is on an inner final interval including
zero. The upper estimates there and in \eqref{rates} hold also at
regular points. At a singular point under \eqref{W} both quantities
in \eqref{loglower} have matching time-averaged upper bounds and
satisfy the exponential distribution estimate \eqref{tail} on
smaller balls. A local bound on $|t|^{1/4}\norm{\nabla u(t)}_2$
implies \eqref{W} there and gives matching pointwise upper bounds.
\end{main}

In \eqref{loglower} one may equivalently use the local
$\dot H^{1/2}$ difference seminorm. On a fixed ball its square
together with $\norm u_2^2$ is equivalent to the squared restriction
norm, and the energy term stays bounded. The singularity assumption
is essential. For $u=e^{-t}(\sin x_2,0,0)$ with constant pressure
both hypotheses hold, yet the squared cutoff increment is $O(r^4)$.

Under \eqref{W}, the lower bound in \eqref{mass} follows by
contraposition from Seregin's terminal superlevel criterion
\cite[Propositions 1.3--1.4]{Ser}. Under \eqref{T} alone, a second
rescaling about a nearest concentration center supplies the half-space
for the backward uniqueness theorem of Escauriaza, Seregin and
\v Sver\'ak \cite[Theorem 5.1]{ESS}. This yields the
energy lower bound and hence the active band in \eqref{window} at
each scale, without any spatial decay assumption on the ancient limit.

\subsection{Rotation averages}
For a unit vector $e$ let $\Pi_e$ be the normalized Haar average of
$u\mapsto O^{-1}u(O\,\cdot\,)$ over rotations fixing $e$. Our distance
takes account of both vector components and the spatial argument.
\begin{main}[Quantitative non-axisymmetry]\label{mainB}
At a singular point under either \eqref{T} or \eqref{W}, for all
sufficiently small $r$,
\begin{equation}\label{asym}
 D(r):=r^{-3/2}\inf_e\norm{(1-\Pi_e)u}_{L^2(Q_r)}
 \ge \exp\{-\exp[C(1+M)^A]\}
\end{equation}
with absolute constants $C,A$. The axis may change at every scale.
\end{main}

The rotation average solves an equation with an additional stress.
We estimate that stress up to the first high level of the speed.
Proposition~\ref{sat} gives a separate test on the terminal slice
under persistent off-axis concentration.

\subsection{One-sided regularity for flows with swirl}
In cylindrical coordinates $(\rho,\theta,z_3)$ write
$\Gam=\rho u^\theta$, $b_-=\max\{-u^\rho,0\}$. For the next result
take norms on the spatial section of a fixed cylinder about an axis
point. Define
\[
 m_t(\ell)=\ell^{-1}\int_{t-\ell^2}^{t}\norm{b_-(s)}_\infty\dd s,
 \qquad H(\ell)=\log\log(L/\ell)
\]
for fixed $L>0$ and sufficiently small $\ell$.
\begin{main}[Inward velocity]\label{mainC}
An axisymmetric suitable weak solution of \eqref{ns}, with swirl allowed,
is regular in the interior,
including the final face, under either of the following uniform
conditions on short windows.
\begin{enumerate}
\item For some $\eps>0$,
$m_t(\ell)^2\le4H(\ell)+(2-\eps)\log H(\ell)$.
One may also use $4H(\ell)+2\log H(\ell)-C_0$ with a sufficiently
large fixed $C_0$.
\item For some $3\le q<\infty$,
\begin{equation}\label{inward}
 B_q=\sup_{t,\ell}\ell^{-1-3/q}
 \int_{t-\ell^2}^t\norm{b_-(s)}_{\wk{q}}\dd s<\infty .
\end{equation}
\end{enumerate}
At $q=3$, \eqref{inward} is precisely
$b_-\in L^\infty_t L^{3,\infty}_x$, with arbitrary finite norm.
Neither test requires separate bounds on $\Gam$ or the axial
velocity. Both apply independently of \eqref{T} and \eqref{W}.
\end{main}

\subsection{Analytic rigidity of the terminal trace}
For a forced past include $f$ on the right of \eqref{ns} and
$f\cdot u$ in the energy inequality. Suppose the force is integrable
up to the final face and take terminal slices by weak continuity.
Write
\[
 v_r(y,s)=r u(ry,r^2s),\quad p_r(y,s)=r^2p(ry,r^2s),\quad
 f_r(y,s)=r^3 f(ry,r^2s).
\]
A \emph{bounded sequence of scales} means $r_j\downarrow0$ with
\[
 \sup_j\left\{
 \esssup_{-1<s<0}\norm{v_{r_j}(s)}_{L^2(B_1)}^2+
 \iint_{Q_1}\big(|\nabla v_{r_j}|^2+
 |p_{r_j}-[p_{r_j}]_{B_1}(s)|^{3/2}\big)
 \right\}<\infty ,
\]
where brackets denote the spatial mean at each time.
\begin{main}[Rigidity of terminal profiles]\label{mainD}
On a bounded sequence let $f_{r_j}\to0$ in $L^1(Q_1)$ and
$f_{r_j}\cdot v_{r_j}\to0$ in distributions there.
Every distributional limit of $v_{r_j}(0)$ is locally square
integrable and real analytic on $B_{1/2}$ off a relatively closed set
of zero one-dimensional Hausdorff measure.

In particular the corrected inlet $a$ of Buckmaster, Coiculescu and
Li \cite[Section 7.4]{BCL}, even up to a remainder in $L^\ell$,
$\ell>3$, is excluded as a terminal trace for every such past,
regardless of symmetry. For a past satisfying \eqref{W} with locally
solenoidal force in $L^1_tL^2_x$, reaching this trace requires
\begin{equation}\label{forcecost}
 \liminf_{r\downarrow0}r^{-1/2}
 \int_{-r^2}^0\norm{f(t)}_{L^2(B_r)}\dd t>0 .
\end{equation}
\end{main}

Section~\ref{inlet} gives a matching path with the force switched
off at the join. Theorem~\ref{mainE} in Appendix~\ref{forward}
addresses continuation from a prescribed trace in a positively
weighted space, and uniqueness among all energy competitors for a
single small inlet.

\subsection{Relation to recent work}
Tan and Yin \cite[Theorems 1.1--1.2]{TY} obtain scale bounds under
weak $L^2_t\mathrm{BMO}_x$ control and terminal energy equality
for flows regular before the last time.
For whole-space solutions, Seregin \cite[Theorem 1.2]{SerT}
proves cubic norm divergence at Type I blow-up. Barker and Prange
\cite[Theorem 1, (10)]{BP} give the logarithmic lower bound for
the cubic integral even on shrinking balls for whole-space mild
solutions under a global weak cubic bound. In that case the half derivative lower bound also follows
from $\norm z_3^3\lesssim\norm z_{3,\infty}\norm z_{3,2}^2$
and $\dot H^{1/2}\subset L^{3,2}$. For classical whole-space
solutions, Tao \cite[Theorem 1.4]{Tao} proves a triple logarithmic
limsup estimate without either local hypothesis. Section~\ref{gradient} compares the whole-space
gradient criterion of Andriamanantena \cite{Andri} with the local
estimates of Theorem~\ref{mainA}.

Shahmurov \cite[Theorems 12.1 and 14.4]{Sh} uses the distance in
\eqref{asym} with an axis chosen at each scale and obtains alternatives
along subsequences. Seregin \cite[Theorem 2.1]{Ser2} rules out
axisymmetric Type I singularities. For exactly axisymmetric
whole-space solutions, O\.za\'nski and Palasek
\cite[Theorem 1.1]{OP} give double exponential derivative estimates
under weak cubic control. Theorem~\ref{mainB} gives an explicit form
of the dependence on $M$ in the lower bound for the distance itself
at every sufficiently small scale.

In the strong Serrin range the inward component suffices in
Neustupa and Pokorn\'y \cite[Remark 2]{NP}. Kubica's interior
criterion \cite[Theorem 1 and Remark 0.2]{Kub} requires a spatial
exponent above three when the time exponent is infinite and the
weight is zero. For whole-space strong solutions, Palasek
\cite[Theorem 1.1]{Pal} assumes
$|\Gam|\le c_*(\log(1/\rho))^{-5/4}$ for sufficiently small $\rho$. Theorem~\ref{mainC} derives decay of circulation
from the one-sided radial bounds by a diffusion stopped in the
original cylinder.

\section{Interior estimates at a final face}\label{interior}
\subsection{Scale control}
For $I_r=(-r^2,0)$ and each center $x$ put
\begin{align*}
 A_x(r)&=r^{-1}\esssup_{I_r}\int_{B_r(x)}|u|^2,&
 E_x(r)&=r^{-1}\iint_{Q_r(x)}|\nabla u|^2,\\
 C_x(r)&=r^{-2}\iint_{Q_r(x)}|u|^3,&
 P_x(r)&=r^{-2}\iint_{Q_r(x)}|p-[p]_{B_r(x)}|^{3/2}.
\end{align*}
The brackets denote a spatial average at each time. In this use
$P_x(r)$ has a center and a radius, distinct from the dyadic
multiplier $P_i$. The four quantities are invariant under rescaling
at the center. The equation tested on compactly supported smooth
vectors gives an absolutely continuous scalar function of time
since $u,u\otimes u,p$ are integrable. The energy bound thus gives a
weakly continuous local $L^2$ representative up to time zero.

\begin{lem}\label{controls}
Under either hypothesis, uniformly for centers in a fixed compact
inner ball and all sufficiently small $r$,
\begin{equation}\label{K}
 A_x(r)+E_x(r)+C_x(r)+P_x(r)\le K_0=C_*(1+M)^{C_*}.
\end{equation}
There are $b_0,d_0\in(0,1)$ with polynomially bounded reciprocals
in $1+M$ such that $C_x(r)\le d_0$ implies
$\norm{u}_{L^\infty(Q_{b_0r/2}(x))}\le c_0/(b_0r)$.
\end{lem}
\begin{proof}
For $0<\theta<1/4$, suppressing the center, one has
\begin{align}
 P(\theta r)&\le C_*\theta^{5/2}P(r)+C_*\theta^{-2}C(r),\label{press}\\
 A(\theta r)+E(\theta r)&\lesssim_\theta
 C(r)^{2/3}+C(r)+P(r)^{2/3} C(r)^{1/3}.\label{lei}
\end{align}
Indeed subtract the double Riesz transform of $u_i u_j$ restricted to
the ball. Its $L^{3/2}$ estimate gives the second term of
\eqref{press}. The harmonic remainder gains $\theta^{3/2}$ by
interior gradient control and $\theta^3$ by volume before division
by $\theta^2$. The local energy inequality with derivatives costing
$r^{-1}$ in space and $r^{-2}$ in time gives \eqref{lei} by
H\"older's inequality. The pressure average drops out by solenoidality.

Under \eqref{T}, $C(r)\lesssim M^{3/2}A(r)^{3/4}$ by integrating
$|t|^{-3/4}$ and using $L^2$ for the remaining three halves of a
power. Under \eqref{W}, $A(r)\lesssim M^2$ by distribution integration,
and on the unit cylinder interpolation between $L^2$ and $L^6$ gives
$C(r)\lesssim A(r)^{3/4}(A(r)+E(r))^{3/4}$. Choose $\theta$ first to
make the pressure coefficient below $1/8$. Young's inequality bounds
the mixed term by $P(r)/8+C_\theta C(r)$. The sublinear powers are
absorbed to yield contraction by $1/2$ of $A+E+P$ up to a polynomial
in $1+M$. Initial bounds are uniform at a fixed inner radius.
Iteration and comparison with the next larger radius prove \eqref{K}.
The argument also applies to shifted final times within the range of
the hypotheses, since the temporal bound improves under a backward shift.

Use the regularity threshold $\eps_0\le1$ of
\cite[Proposition 1.4]{Ser2}. Its criterion uses the pressure
itself. For each application replace $p$ by $p-[p]_{B_{b_0r}}(t)$
on that cylinder. The equation and the energy inequality are
unchanged since the added flux pairs with a spatial divergence.
Set
\[
 b_0=\min\{1/8,(\eps_0/(4C_*K_0))^{2/5}\},
 \qquad d_0=\eps_0 b_0^2/(4(1+C_*)).
\]
Then \eqref{press} and inclusion give $C(b_0r)+P(b_0r)<\eps_0$
if $C(r)\le d_0$. This proves the assertion.
\end{proof}

\subsection{Localization and compactness}\label{compact}
We use the partial regularity theory of Caffarelli, Kohn and
Nirenberg \cite{CKN} at the top of a cylinder. For the unforced
solution the set of regular points is relatively open up to that
face. If a backward
cylinder is bounded in velocity then $C(r)=O(r^3)$ there at its
top center. Iterating \eqref{press} with a fixed contracting ratio
gives $P(r)\to0$. Choose one radius with strict smallness and
subtract its pressure mean. At an interior time one may extend this
gauge by zero outside that time interval. The two raw integrals
at this fixed radius vary continuously with the top point by
absolute continuity of integration. Smallness persists on a
neighborhood, giving boundedness on the smaller cylinders, also
for slightly later tops whenever they belong to the domain.

The singular set on the final face has $\mathcal H^1$ measure zero.
Indeed the second part of
\cite[Proposition 1.4]{Ser2} gives at each singular point arbitrarily
small cylinders with $\iint|\nabla u|^2\ge c r$. Select disjoint balls
of radii at most $\delta$ whose fivefold enlargements cover the set
locally. Their radii sum to at most a constant times the dissipation
in the final $\delta^2$ time interval, which tends to zero. The
space-time version uses symmetric parabolic balls containing
these backward cylinders. Select a disjoint Vitali subfamily of
the symmetric balls, so the corresponding backward cylinders are
also disjoint. First this gives locally finite parabolic length,
hence zero space-time volume. The singular set on each compact
inner cylinder is closed. Apply the covering again there inside
open neighborhoods of arbitrarily small dissipation to obtain
zero parabolic length. At the last face only the backward
cylinders are used in charging dissipation.

\begin{lem}[Compactness through the final slice]\label{slices}
On cylinders with uniform local energy and $L^{3/2}$ pressure bounds
for suitable weak solutions, and forces tending to zero in $L^1$,
the velocities are compact in $L^3$ on smaller cylinders up to the
top. Along a convergent subsequence the slices converge in
distributions at moving times approaching the final time. If the
work tends to zero in distributions, the limit is suitable.
\end{lem}
\begin{proof}
Multiply by an
inner cutoff and expand in a larger periodic box. High modes have
uniformly small $L^2_{t,x}$ tails by the gradient bound. Each fixed
coefficient has bounded variation in time by the equation and is
bounded by energy, hence compact in $L^2_t$. Energy interpolation gives
$L^{10/3}_{t,x}$, so interpolation gives strong cubic convergence,
including uniform integrability near the top. Pressure converges weakly
in $L^{3/2}$ after subtraction of spatial means. For the energy
inequality use weak--strong convergence of pressure times velocity
and lower semicontinuity of dissipation. With forces one needs in
addition convergence of their work in distributions.

For a fixed smooth spatial test the time modulus on an interval of
length $h$ is at most $C_\phi(h+h^{1/3})+o(1)$, by energy, pressure
and the vanishing force. Averaging on short intervals proves convergence
in distributions of the slices at varying times tending to any fixed
time, including zero. On expanding domains take a diagonal subsequence,
fixing the pressure gauge by a common unit ball on each sufficiently
large cylinder. Relative to a larger ball the norm cost depends only
on its radius. Restriction to any fixed cylinder preserves the weak
convergences, including weak star convergence in $L^\infty_tL^2_x$.
Subtraction of the spatial mean is a bounded linear map in $L^{3/2}$.
Thus lower semicontinuity passes \eqref{K} with the same constant
on every such cylinder. Weak time continuity puts the bound for $A$
on all slices. To see that suitability passes in the time-slice
form, first pass in the distributional inequality with compact time
support below the top. Approximate an interval ending at a Lebesgue
time by decreasing the time cutoff linearly over a final interval
of length tending to zero. This recovers the slice inequality for
almost every time. A countable dense family of nonnegative tests
and continuity in their smooth norms gives a common set of times.
\end{proof}

\begin{lem}[Analyticity up to the top]\label{analytic}
A bounded unforced solution on an interior cylinder with pressure in
$L^{3/2}$ has a spatially real-analytic trace on smaller balls at the
top. On fixed smaller unit cylinders, bounds for any fixed number of
spatial derivatives are polynomial in the speed bound and the pressure
oscillation norm.
\end{lem}
\begin{proof}
For nested cutoffs write $v=\zeta u$ with $\zeta=1$ near $\supp\chi$,
$p_l=R_iR_j(v_i v_j)$, with summation and whole-space Riesz transforms.
Then $H=p-p_l$ is harmonic there. The localized equation for $z=\chi u$
is
\begin{align}
 (\partial_t-\Delta)z&=F-G,\qquad G=\chi\nabla H,\label{loc}\\
 F&=-\diver\{\chi(u\otimes u+p_l I)+2u\otimes\nabla\chi\}
 \notag\\
 &\hspace{12mm}+(u\otimes u+p_l I)\nabla\chi+u\Delta\chi .\notag
\end{align}
Divergence acts in the second index. Interior harmonic estimates give
$G\in L^{3/2}_t C^k_x$ at every fixed order. The other terms, before
the indicated divergence, are uniformly in $L^8_x$ by the strong
Riesz bounds. Start the heat formula at a slightly earlier time.
On an annulus of frequency $N$, the kernel after $d=0,1$ derivatives
is bounded by
\begin{equation}\label{kernel}
 C_L N^{3+d}e^{-cN^2s}(1+N|x|)^{-L}.
\end{equation}
This follows by rescaling and integration by parts in the annulus,
absorbing polynomial factors in $N^2s$. The $L^8$ to supremum cost
after time integration is $O(N^{1+3/8-2})=O(N^{-5/8})$.
Initial data give a rapidly decreasing tail after a time gap. The same
holds for $G$ by spatial differentiation and time integrability.

Differences split at inverse displacement now give $C^{0,1/2}$ in
space. Given $C^{k,1/2}$, nested cutoffs and products preserve this
class. Annular Riesz kernels on a slightly enlarged band have bounded
$L^1$ norm. Cancellation against Taylor polynomials gives bands
$O(N^{-k-1/2})$ for $p_l$, with its low frequencies controlled by $L^2$.
The integrated heat estimate gains one more derivative. Summing
differences with one extra Bernstein factor below inverse displacement
preserves the half exponent. Finite iteration proves the polynomial
bounds. Equation \eqref{loc} on smaller sets gives absolute continuity
in time with values in every fixed spatial $C^k$ after taking the
corresponding additional derivatives. Vorticity $\om=\curl u$ has
bounded time derivative there by its equation.

For the factorial estimate rescale a cylinder strictly inside the
smooth region to size one. Put $d=\min(1-|x|,\sqrt{1+t})$ and let
$Z_j$ be the sum, for $u$ and $\om$, of the suprema of $d^j$ times
the maximum absolute value of their ordered spatial derivatives of
order $j$. At radius $\delta=d/(Lj)$ use
\[
 |\nabla h|\le C(\delta^{-1}\norm h_\infty+\delta\norm F_\infty)
\]
at the top center for $(\partial_t-\Delta)h=F$ or at the center
for $-\Delta h=F$. In the heat formula the differentiated kernel
integrates to $C\delta$ and derivatives on cutoffs can be moved to the
kernel away from the center at cost $C/\delta$. The elliptic estimate
follows by the Newton potential and harmonic interior estimates.
Throughout the smaller cylinder $d$ drops by a factor at worst
$1-2/(Lj)$, with bounded loss to power $j$ for $L\ge4$.

Apply these estimates after $j-1$ derivatives to
$-\Delta u=\curl\om$ and
$(\partial_t-\Delta)\om=-u\cdot\nabla\om+\om\cdot\nabla u$. Since
$d\le1$, we obtain
\[
 Z_j\le CLj Z_{j-1}+
 \frac C{Lj}\left(Z_j+\sum_{i=0}^{j-1}\binom{j-1}{i}Z_i Z_{j-i}\right).
\]
Take $L$ a large absolute multiple of $B=1+Z_0$ and absorb all terms
in $Z_j$. In the induction $Z_i\le B H_0^i i!$ the other products
cost at most $CB/L$ of the target since
$\sum_{i=1}^{j-1}\binom{j-1}{i}i!(j-i)!\le j j!$.
The first term costs $CL/H_0$. Choosing $H_0$ large proves the
factorial estimate. Taylor's formula on inner balls, where $d$ stays
positive, applies also at time zero by the time continuity just proved.
\end{proof}

\section{The nearest concentration center}\label{nearest}
The second rescaling rests on three estimates. Lemma~\ref{controls}
applies at the test radius \emph{before} taking a limit, so every
interior center of a growing ball has the same smallness threshold.
Strong $L^3$ convergence in Lemma~\ref{slices} preserves the positive
lower bound on the cubic integral in $Q_1$ centered at the chosen
boundary point, now the origin. In the limiting
half-space, \eqref{K} controls pressure oscillations and
Lemma~\ref{analytic} supplies the derivative bounds for the
backward uniqueness argument. The pressure bound on balls of radius
four then permits continuation to earlier times.

\begin{prop}\label{zero}
Let $v$ be an ancient suitable solution on $\R^3$, satisfying
\eqref{T} globally and \eqref{K} for all centers and all radii on the
final face. If its distributional trace vanishes, every terminal point
is regular.
\end{prop}
\begin{proof}
Translate a putative terminal singularity to zero. The smallness
implication in Lemma~\ref{controls} holds at every radius here, since
its last step uses only \eqref{K} at the test scale. Fix a regular
terminal point $x_*$ by the covering argument. The set
\[
 F_\rho=\{x:C_x(\rho)\ge d_0\}
\]
is closed by continuity of translated integrals and contains zero.
On a fixed neighborhood of $x_*$ we have $C_x(\rho)=O(\rho^3)$
uniformly. Thus $l_\rho=\dist(x_*,F_\rho)\in[c_*,|x_*|]$ for all
small $\rho$, with $c_*>0$. Choose a nearest point $y_\rho$ and a
rotation $O_\rho$ with $l_\rho O_\rho e_1=x_*-y_\rho$. Set
\[
 V_\rho(y,s)=\rho O_\rho^t v(y_\rho+\rho O_\rho y,\rho^2s).
\]
Multiply the pulled-back pressure by $\rho^2$. The unit cubic
quantity of $V_\rho$ at $y$ equals $C_{y_\rho+\rho O_\rho y}(\rho)$.
Inside the open ball
\[
 2(l_\rho/\rho)y_1>|y|^2
\]
this is strictly below $d_0$. Apply smallness \emph{before}
passing to the limit. Each such center gives the bound $c_0/b_0$
on its cylinder of radius $b_0/2$. Each rational center in $y_1>0$
eventually qualifies, and the resulting cylinders cover that
half-space on a common time interval.

The fields $V_\rho$ retain \eqref{T}, \eqref{K} and zero terminal
trace on all of space. Lemma~\ref{slices} gives a subsequential
limit $V$ as $\rho\downarrow0$, with the same bounds and trace.
Use strong cubic convergence from a larger cylinder at the origin
and almost everywhere convergence on a countable exhaustion. Then
\begin{equation}\label{limit}
 V(0)=0,\qquad \iint_{Q_1}|V|^3\ge d_0,\qquad
 |V|\le c_0/b_0\quad(y_1>0,\ -b_0^2/4<s<0).
\end{equation}
Only the unit integral needs to survive at the new origin.

Set $r=b_0/8$, $H=r^2/4$. For every $y_1>1$ use $Q_r(y)$,
subtracting the spatial pressure mean there. By \eqref{K} and
Lemma~\ref{analytic}, $V$ and its first three spatial derivatives
are uniformly bounded on this half-space for $-H\le s\le0$.
On $y_1>1$, $0<\sigma<H$, put $w(y,\sigma)=\curl V(y,-\sigma)$.
Then
\[
 (\partial_\sigma+\Delta)w
   =V(y,-\sigma)\cdot\nabla w-w\cdot\nabla V(y,-\sigma),
 \qquad w(y,0)=0 .
\]
The trace follows by continuity in time of spatial derivatives up
to the top and the distributional identity $V(0)=0$. In particular
$\partial_\sigma w$ and $\nabla^2w$ are bounded even up to the
edges of the strip. For a rotation $O$ taking $e_3$ to $e_1$ set
\[
 W(x,t)=\frac{w(e_1+\sqrt H\,O x,Ht)}{1+\norm{w}_\infty}
 \qquad (x_3>0,\ 0<t<1).
\]
Then $|(\partial_t+\Delta)W|\le C(H+\sqrt H)(|W|+|\nabla W|)$,
$W(\cdot,0)=0$, $|W|\le1\le e^{|x|^2}$, and $W,\partial_tW,\nabla^2W$
are square integrable on every bounded portion. Thus
\cite[Section 5, (5.1)--(5.4), Theorem 5.1]{ESS} gives zero
vorticity there without lateral boundary data.

At each strictly negative time in this strip $V$ is spatially
analytic throughout space by \eqref{T} and Lemma~\ref{analytic}.
Thus its curl vanishes everywhere. Bounded harmonic velocities
are spatial constants. Weak continuity gives
$\int_{B_R}|V(s)|^2\le K_0 R$ on every slice in $I_R$,
so letting $R\to\infty$ removes them.
This growth condition matters even under \eqref{T}. The ancient
pair $v=t e^t e_1$, $p=-(1+t)e^t x_1$ has zero terminal velocity
and bounded $\sqrt{-t}\norm v_\infty$ but $A_0(R)$ grows quadratically.

Fix a zero slice $-\sigma_*$ with $0<\sigma_*<H$. To continue
back to $-2$ use the velocity bound $M/\sqrt{\sigma_*}$ and
\[
 \int_{-16}^0\int_{B_4(x)}|p-[p]_{B_4(x)}|^{3/2}\le16K_0
\]
for the pressure of $V$, uniformly in $x$. They control every
unit backward cylinder with top time in $[-2,-\sigma_*]$,
including the earlier margin for interior estimates. Apply the
same half-space argument with reversed time $-\sigma_*-s$ and
length $2-\sigma_*$. Spatial analyticity and the large-ball bound
give $V=0$ back to $-2$, contradicting \eqref{limit}.
\end{proof}

\subsection{Positive density and strong convergence}
Suppose under \eqref{T} that
$a_j=r_j^{-1}\int_{B_{r_j}}|b|^2\to0$ at a singular point.
Choose $L_j\to\infty$ slowly enough that $L_j a_j\to0$ and dilate by
$r_j/L_j$. On every fixed ball the rescaled final energy is at most
$L_j a_j$ eventually. This intermediate dilation is essential to
obtaining zero trace on all of space. Compactness gives an ancient
solution with \eqref{K} at all radii and centers. Every fixed scale
at the origin retains $C_0(r)\ge d_0$ by strong cubic convergence.
A bounded point would have $C_0(r)=O(r^3)$ as $r\downarrow0$.
This contradicts Proposition~\ref{zero}. The same argument with a
sequence of flows gives a single $c(M)>0$. In detail, first
normalize an inner cylinder on which the bounds hold for all
centers in the half ball and all radii below $1/4$. Failure of
a common positive lower limit would give flows and radii
$r_j<1/j$ there with $a_j<1/j$. With $L_j=\sqrt j$ every fixed
rescaled cylinder eventually lies in the region of uniform bounds
and its final energy tends to zero. The same contradiction applies.
Halving the resulting lower limit allows the starting radius to
depend on the flow. The upper bound follows by weak continuity.

Under \eqref{W} one can instead apply \cite[Propositions 1.3--1.4]{Ser}
on an inner cylinder normalized by \eqref{K}. Its pressure and
dissipation hypotheses are bounded by $K_0$. The terminal slice
used there agrees almost everywhere with our weak trace by local
continuity at regular points and zero length of the singular set.
At a singular point
the contrapositive gives for some $\eps=\eps(M)>0$
\begin{equation}\label{Ser}
 |\{x\in B_r:|b(x)|>\eps/r\}|>\eps r^3.
\end{equation}
This gives \eqref{mass} with $c=\eps^3$.

For strong convergence in either case cover the compact portion of
the terminal singular set by finitely many small balls with radii
summing to less than $\delta$. For all sufficiently late times their
total energy is at most $K_0\delta$, and the same holds at zero.
On the compact complement a finite cover by regular cylinders gives
uniform convergence by Lemma~\ref{analytic}. Let $\delta\downarrow0$.
This step uses the uniformity in the center of \eqref{K}.

\subsection{A local frequency window}
If no uniform lower estimate in \eqref{window} holds for $p=2$,
choose flows and cutoffs indexed by $l$ for which the bound $1/l$
fails with $J=l$, $\eta=1/l$ at arbitrarily large indices. Let
$\rho_l>0$ be an inner radius on which the cutoff is one and
\eqref{K} holds for smaller radii and inner centers. Write
$A_l=\sup_t\norm{z_l(t)}_1$ on this inner time interval. Choose a
failing radius $r_l=2^{-j_l}<\min(1,\rho_l)/l$ so small that
$A_l r_l^2\le\rho_l^4$, and a failing slice $|t_l|\le r_l^2/l$.
Dilate by $r_l$ and take an ancient limit $v$. As above its origin
is singular. Moving slices converge in
distributions to $v(0)$. Under \eqref{W}, layer integration gives
$\int_D |v_l(t)|\le(3M/2)|D|^{2/3}$ for the rescaled velocities
at almost every time on each inner ball. The left side is weakly
lower semicontinuous in $L^2$ there. Weak continuity therefore
extends the bound to every slice, and slice convergence with the
energy bound passes it to the limit. Exhausting space gives the
same estimate for the equivalent norm
$\sup_D|D|^{-2/3}\int_D |v|$ over measurable sets of finite measure.
The equivalent norm can enlarge $M$ by a fixed factor. Apply
\eqref{Ser} to the limiting solution itself, using its own
pressure and dissipation bounds. Under \eqref{T} use
Proposition~\ref{zero}. Thus in both cases $v(0)$ is nonzero.

The rescaled cutoff slices have $L^1(B_D)$ mass at most
$C(M)D^2$ for $1\le D<\rho_l/r_l$ by \eqref{K} and Cauchy--Schwarz.
For larger $D$ the bound $A_l r_l^{-2}\le D^4$ suffices. The limit
retains the quadratic bound at every fixed $D$. Hence convergence
holds against Schwartz
functions. Each fixed band converges locally uniformly by derivative
bounds on the convolution and equicontinuity on compact sets.
The exact scaling is
\[
 P_k[r_l z_l(t_l,r_l\,\cdot\,)](y)
     =r_l(P_{j_l+k}z_l)(t_l,r_l y).
\]
The $L^2(B_1)$ norm of this expression is less than
$2^{-k/2}/l$ for $|k|\le l$. Thus $P_k v(0)$ vanishes in $B_1$
for every integer $k$. A compactly
supported Fourier distribution has analytic inverse transform. Each
band therefore vanishes globally. The trace has Fourier support at
zero, hence is a polynomial. Its $O(D^2)$ growth in $L^1(B_D)$
rules out every nonzero polynomial.

For fixed $J$ the same convolution estimates give a uniform supremum
bound on the unit ball at all sufficiently small dyadic scales and
$|t|\le\eta r^2$, using $\eta\le1$. Volume gives the upper estimates
and the lower ones for $p\ge2$. For $p<2$ use
$\int |w|^2\le\norm w_\infty^{2-p}\int |w|^p$ on the same good
band. This proves \eqref{window}.

At a point where that rescaled band exceeds a fixed $c>0$ in modulus,
truncate its convolution to $B_D$. For large fixed $D$ the error is
below $c/4$ by the growth bound. Values of rescaled speed below a
small $c'$ contribute at most $c/4$. On the rest use the kernel
supremum and the $L^2(B_D)$ estimate $C\sqrt D$. Cauchy--Schwarz
gives
\[
 |\{x\in B_{Dr}:|u(t,x)|>c'/r\}|\ge c'' r^3
 \quad (|t|\le\eta r^2).
\]
Dyadic comparison and layer integration up to $c_R/\sqrt{|t|}$ give
the cubic part of \eqref{loglower}. More explicitly, integrate
over the disjoint speed ranges $(c'/(2r),c'/r]$, on each of
which the level-set lower bound at $c'/r$ suffices. There are
$\gtrsim\log(1/|t|)$ dyadic radii with $Dr<R$ and
$|t|\le\eta r^2$. For the half derivative retain one index $j$
in each successive group of $2J+1$ indices at equal spacing, so
the good windows are disjoint. Each contributes a constant to
$\sum_i 2^i\norm{P_i z}_2^2$ by the lower bound at $p=2$.
Plancherel and bounded overlap prove the other part. For the restriction
norm apply this argument with the cutoff supported in $B_R$,
multiply any extension by that cutoff and take the infimum.
Boundedness of multiplication follows at once
by splitting the difference quotient of the product and using
Lipschitz continuity of the cutoff.

\section{The weak cubic hypothesis}\label{weak}
\subsection{The endpoint of the band estimates}
Chemin and Planchon \cite[Theorem 3]{CP} obtain a
$\dot B^{1/2}_{2,\infty}$ bound for the remainder after the first
two Picard terms under critical Besov control. Here \eqref{allp}
concerns the full localized velocity, including the endpoint $p=1$.
The additional assertion \eqref{allp} concerns the whole cutoff
field. In \eqref{loc}, $v$ is uniformly weak cubic and is in
$L^{10/3}_{t,x}$ by energy. Riesz transforms on $L^{3/2,\infty}$
are bounded by interpolation, so $p_l$ is uniformly weak $3/2$ and
belongs to $L^{5/3}_{t,x}$. Thus $G$ still has every fixed spatial
derivative in $L^{3/2}_t L^\infty_x$ with compact support.
Its annular contributions after heat integration are rapidly decreasing.

The kernel \eqref{kernel} maps $\wk a$ to $L^p$ for $1<a<p\le\infty$
with norm at most
$C N^{d+3(1/a-1/p)}e^{-cN^2s}$. Indeed the $L^1$ kernel controls
the equivalent weak norm and the $L^{a',1}$ kernel controls the
supremum. Integrate distribution functions up to that supremum.
For equal strong exponents use Young's inequality. Starting the heat
formula at an earlier Lebesgue time, the initial term is negligible
on a later interval. Take $a=3/2$. Integration costs $N^{-2}$, giving
the exponent $1+3(2/3-1/p)-2=1-3/p$ for $p>3/2$.

To reach $p=1$, use this bound first on larger cutoffs and earlier
intervals. Only two shrinkages are needed. For each smooth coefficient
in \eqref{loc} split at $N/32$ by a smooth low pass. The remainder
is rapidly decreasing in $L^{3,1}$, $L^2$ and $L^\infty$, hence
gives negligible $L^1$ products with the original quadratic and
linear factors. For the low coefficient times $p_l$ one may insert
a smooth enlarged annulus equal to one on $[N/3,3N]$ into the
double Riesz transform. This has a uniformly integrable kernel even
at the $L^1$ endpoint. In the product $v\otimes v$, two factors below
$N/16$ miss the output band. The rest is a high tail times either
the full field or its low pass. Each remaining linear term likewise
contains a high tail.

First the $L^2$ tail is $O(N^{-1/2})$ by summation. Its product with
the weak cubic field is weak $6/5$ of the same size by weak H\"older.
Mapping to $4/3$ costs $N^{1/4}$, and the integrated derivative
costs $N^{-1}$. This gives $N^{-5/4}$, with the linear term bounded
by $N^{-3/2}$ using an $L^4$ coefficient. Next interpolate the
$4/3$ and $2$ estimates with weights $2/3,1/3$ into $L^{3/2,1}$.
This follows also by splitting the Lorentz integral where the two
distribution estimates cross. The high tail is $O(N^{-1})$ there.
Pair with weak $3$ into $L^1$ and integrate the differentiated heat
kernel to obtain $O(N^{-2})$. Linear terms use the $4/3$ tail and
an $L^4$ coefficient. Interpolation proves the entire range of
\eqref{allp}. Transition bands of the smooth splits have uniform
$L^1$ kernel bounds.

\subsection{Time continuity, local energy and the terminal scale}
At $p=2$ the same kernel bounds before integration give
$\norm{P_j F}_2+\norm{\Delta P_j z}_2\lesssim N^{3/2}$, including
the inhomogeneous low block at $N=1$. Sum $h N^{3/2}$ for
$N\le h^{-1/2}$ and $N^{-1/2}$ above it. The $G$ term costs in
total $O(h^{1/3})$. We get
\begin{equation}\label{mod}
 \norm{z(t+h)-z(t)}_2\lesssim h^{1/4}.
\end{equation}
The continuous blocks sum uniformly into $L^2$, and Fatou on a
subsequence gives the weak cubic estimate on every slice.
For an inner cutoff the distribution bound split where the weak
cubic and strong sixth power bounds cross yields
\begin{equation}\label{quartic}
 \norm z_4^4\lesssim \norm z_{3,\infty}^2\norm z_6^2.
\end{equation}
Thus $u$ belongs locally to $L^4_{t,x}$. Mollify the equation in
space and time on interior sets. The commutator between the mollified
product and the product of mollifications tends to zero in $L^2$
and pairs with bounded $L^2$ gradients. Pressure pairs by
$L^{3/2}$ and $L^3$ convergence. This proves local energy equality,
with endpoints by \eqref{mod}. In particular suitability under this
hypothesis follows already for distributional energy solutions.
Under \eqref{T} the same proof on strictly negative subintervals
suffices for interior suitability.

Let $I$ be any interval of length $r^2$ in the inner final interval.
We claim
\begin{equation}\label{short}
 \int_I\norm{\nabla z}_2^2\dd t\lesssim r.
\end{equation}
Testing with $\chi^2$ and integrating the harmonic pressure by parts
gives, with brackets denoting endpoint differences,
\begin{align*}
 \tfrac12[\norm z_2^2]+\int_I\norm{\nabla z}_2^2
 &=\int_I\int \big\{|\nabla\chi|^2 |u|^2+
 \chi(|u|^2+2p_l)u\cdot\nabla\chi-z\cdot G\big\}.
\end{align*}
Apart from $G$ the flux costs $O(r)$ by uniform local $L^{6/5}$
bounds on $|u|^2,p_l$ and $u\in L^2_t L^6_x$. For a real even
low pass $S$ equal to one below $1/r$ and zero above $2/r$ subtract
the exact identity
\[
 \tfrac12[\norm{Sz}_2^2]+\int_I\norm{\nabla Sz}_2^2
 =\int_I\la S^2z,F-G\ra .
\]
The projected equation has integrable $L^2$ derivative. The unresolved
endpoint energies are $O(r)$ by \eqref{allp}. The low dissipation
and $F$ pairing each cost $O(\sum_{N\lesssim 1/r} N)=O(r^{-1})$
per unit time, pairing $N^{-1/2}$ with $N^{3/2}$ on enlarged annuli.
The harmonic term now involves only $(1-S^2)G$, rapidly decreasing
in $1/r$ in $L^1_t L^2_x$. This cancellation proves \eqref{short}.

For a lower bound put $I_r=(-r^2,0)$. By \eqref{mass} and \eqref{mod},
$\norm u_{L^2(B_{Lr})}\ge c\sqrt{Lr}$ throughout $I_r$ for large
fixed $L$. The average on $B_{Ar}$ has modulus at most $CM/(Ar)$,
so choosing $A\gg L$ removes at most half this norm on $B_{Lr}$.
Poincar\'e on $B_{Ar}$ yields
\[
 \int_{B_{Ar}}|\nabla u(t)|^2\ge c_1/r
 \quad\text{for almost every }t\in I_r .
\]
Thus dissipation is at least $c_1r$. Choose $R>A$ and test with a
nonnegative cutoff $\phi$ equal to one on $B_{Rr}$, supported in
$B_{2Rr}$ and bounded by one. The right side of the local energy
balance, apart from $H$, is at most
\[
 C r/R+C r/\sqrt R .
\]
Indeed the squared mass is $O(Rr)$, the $L^{6/5}$ cost of the stress
on this ball is $O((Rr)^{1/2})$, and
$\int_{I_r}\norm z_6\lesssim r^{3/2}$ by \eqref{short}.
The harmonic term after integration by parts costs
$O((Rr)^2 r^{2/3})=o_R(r)$. Choose $R$ large and then $r$ small.
We obtain
\[
 c_1r\le\int\phi(|u(-r^2)|^2-|b|^2)
 \lesssim\sqrt{Rr}\,\norm{z(-r^2)-z(0)}_2 .
\]
Together with \eqref{mod} this proves \eqref{rates}.

\subsection{Distribution in time and exact logarithmic weights}
Let $\mathcal F(t)=\norm{z(t)}_{H^{1/2}}^2+\norm{z(t)}_3^3$.
For $|I|=r^2$ and $L\ge0$,
\begin{equation}\label{tail}
 |I|^{-1}|\{t\in I:\mathcal F(t)>C_1(1+\log(1/r)+L)\}|
 \le C_2 e^{-L}.
\end{equation}
Split both frequency and speed at $1/\ell$, $\ell=r e^{-L}$.
The low contributions cost $O(1+\log(1/\ell))$ by \eqref{allp}
and layer integration. High frequencies cost $C\ell\norm{\nabla z}_2^2$,
and large speeds cost $\ell\norm z_4^4$ bounded by the same expression
up to constants by \eqref{quartic}. The mean of this remainder is
$O(e^{-L})$ by \eqref{short}. Markov's inequality gives \eqref{tail}.
Integration gives the claimed averaged estimate. Taking
$L=B\log(1/r)$ on the consecutive intervals $(-2r^2,-r^2)$
with $r^2=2^{-j}$ gives a single exceptional set of length
$O_B(h^{1+B/2})$ in $(-h,0)$, for each $B>0$. Outside it the
matching bounds hold pointwise.

By \eqref{window} and \eqref{allp} the sequence
\[
 2^{j(3/p-1)}(1+j)^{-\alpha}\norm{P_j z(0)}_p
\]
belongs to $\ell^q$, $0<q<\infty$, precisely for $\alpha>1/q$.
For $q=\infty$ the criterion is $\alpha\ge0$. Decreasing the smoothness
exponent admits every logarithmic power and increasing it excludes
all. This follows by comparison with the weighted series on successive
disjoint windows. In particular
\[
 \int_{1<|\xi|<N}|\xi|\,|\widehat{z(0)}(\xi)|^2\dd\xi\asymp\log N ,
\]
and multiplication by $\log^{-\alpha}(2+|\xi|)$ before taking the
squared half norm requires exactly $\alpha>1/2$. The distribution
of $|b|$ on any inner ball containing the point is comparable to
$\lambda^{-3}$ at all high levels by \eqref{Ser} and \eqref{W}.

\subsection{The gradient condition}\label{gradient}
Assume only $\sup_{t<0}|t|^{1/4}\norm{\nabla u(t)}_2<\infty$ locally
in addition to the distributional equation, energy and pressure
hypotheses. Set $\tau=-t$.
Sobolev on a ball gives $\norm u_6\lesssim\tau^{-1/4}$ and
$\norm{\nabla p_l}_{3/2}\lesssim\norm v_6\norm{\nabla v}_2
\lesssim\tau^{-1/2}$. Expand the convection in \eqref{loc}.
For $0<h\le\tau$ the free increment, the heat kernel from $3/2$
to $2$, and the harmonic part give
\begin{align*}
 \norm{z(t+h)-z(t)}_2
 &\lesssim h^{1/2}\tau^{-1/4}
 +\int_0^h(h-s)^{-1/4}(\tau-s)^{-1/2}\dd s+h^{1/3}\\
 &\lesssim h^{1/4}.
\end{align*}
The free bound uses $1-e^{-x}\le\sqrt x$. Start on Lebesgue slices
and extend by continuity. When $\tau\ge N^{-2}$ the gradient gives
$\norm{P_j z}_2\lesssim N^{-1}\tau^{-1/4}\lesssim N^{-1/2}$.
At later times compare with the slice at $-N^{-2}$. Below $c\lambda$
Bernstein now gives a supremum sum $O(c\lambda)$, while the higher
$L^2$ tail is $O_c(\lambda^{-1/2})$. Taking $c$ small and using
Chebyshev proves \eqref{W} in a smaller ball. In the preceding split
with $\ell=\sqrt{\tau}$ the remainder is now bounded at each time,
by lower semicontinuity also on exceptional slices.

This completes Theorem~\ref{mainA}. In the whole-space classical
setting the global gradient hypothesis is the enstrophy Type I
condition in Andriamanantena \cite[Sections 7--8, (47)--(69)]{Andri}.
There the per-band estimates, $1/4$ time modulus and dissipation
law already give much of the spectral information. In particular,
(61) there controls a filtered terminal profile.
Choose a dyadic low pass $S_K=\sum_{2^i\le K}P_i$ and $K=L'/r$
for dyadic $r$ and a large fixed dyadic $L'$. The cited estimate
gives $\norm{S_K b}_{L^3(B_r)}^3\gtrsim\log L'$. The part below
$c/r$ costs $O(c)$ in $L^3(B_r)$ by (50) there and Bernstein.
This leaves a bounded number of bands, and (56) there controls
their variation on a short interval of order $r^2$.
The local estimates \eqref{window} and \eqref{loglower} apply
also under \eqref{T} or \eqref{W} alone.

For Alp\"oge and Buckmaster \cite[Theorem 1.1, (1.6)--(1.7)]{AB}
the relevant input is the upper gradient estimate. Their theorem
assumes a smooth profile with period and isometry satisfying
(1.2)--(1.3) there. The periodic $H^1$ bound gives the local
gradient hypothesis on coordinate balls.

\section{A stopped diffusion for angular momentum}\label{swirl}
The proof of Theorem~\ref{mainC} separates two events for the
diffusion representing angular momentum. Escape through the caps
or the lateral wall is controlled in Lemma~\ref{nash} by the
local energy estimate \eqref{exit}, even for an unbounded axial
drift. Survival inside the cylinder, away from the axis, is where
the inward radial velocity enters. At the weak cubic endpoint,
Section~\ref{endpt} distinguishes paths still under the changed
drift from all surviving paths by the density equation
\eqref{release}.

The window in \eqref{inward} is invariant under the Navier--Stokes
dilation. With $p=2q/(q-3)$ for $q>3$ and $p=\infty$ for $q=3$,
rearrangement gives
\[
 \int_I\norm{b_-(t)}_{q,\infty}\dd t
 \le p' |I|^{(1+3/q)/2}\norm{b_-}_{L^{p,\infty}_t L^{q,\infty}_x}.
\]
Thus the weak mixed condition suffices. Xie \cite[Paper 4,
Theorem 3.7]{Xie} uses a weak cubic condition on the inward normal
component relative to spheres, together with a space-time Lorentz
bound. The test on $b_-/\rho$ in \cite[Paper 11, Proposition 2.3]{Xie}
involves smallness at the weak $3/2$ endpoint.

Zhang's one-sided Type I bound \cite[Theorem 1.1]{Zhang} yields
bounded $m_t$. In a whole-space continuation problem with controlled
circulation, Shahmurov \cite[Theorem 3.6 and Remark 3.7]{ShW} allows
arbitrary finite bounds on the critical windows of the inward
velocity generated after a regular time. The proof there first treats
the total inward part. Here the first criterion allows $m_t$ to
grow on shrinking windows. For control of the meridional field
see Chen, Tsai and Zhang \cite[Theorem 1.3]{CTZ}.

\subsection{Choosing a regular boundary}
Consider a compact subcylinder about a putative singularity.
The singular set has zero parabolic length. An off-axis singularity
would give a whole circle at one time. The projections of the compact
singular set onto the axial coordinate and onto time have zero
length, by the parabolic covering. We can therefore choose horizontal
caps above and below the point, a lateral cylinder and an earlier
time slice with regular neighborhoods. Let $t_0$ be this earlier time
and $T_*$ the first singular time in the closed region.
Lemma~\ref{analytic} applies by a finite cover on each strip
$[t_0,t]$, $t<T_*$, and uniformly on a collar of the caps and wall
up to $T_*$. In fact \eqref{loc} gives $\partial_t u\in L^{3/2}_t C^k_x$
locally there for each fixed $k$, so the drift off the axis is
H\"older continuous in time.

Rotation averaging the equation preserves $u$ and gives an
axisymmetric pressure. The azimuthal equation off the axis gives
\begin{equation}\label{angular}
 \partial_t\Gam=(\Delta-u\cdot\nabla-2\rho^{-1}\partial_\rho)\Gam .
\end{equation}
Run the diffusion with this spatial generator backwards from $(x,t)$,
using coefficients at $t-v$ at elapsed time $v$. Stop at radius
$\delta>0$, at the outer lateral wall or caps, or at elapsed time $h$.
Until stopping, its radius is
\begin{equation}\label{radius}
 R_s=\rho+\sqrt2\,B_s-\int_0^s
 \big(R_v^{-1}+u^\rho(X_v,t-v)\big)\dd v .
\end{equation}
Here $B$ is standard one-dimensional Brownian motion, obtained by
integrating the unit radial direction, extended by a unit vector after
stopping. The Laplacian of $\rho$ contributes $1/\rho$, canceling
half the singular drift. It\^o's formula gives angular momentum as
the expectation of the stopped value. Time smoothing is legitimate
on compact earlier intervals by absolute continuity in continuous
spatial norms. Let $K$ bound $|\Gam|$ on the initial slice and
the regular caps and wall. For $h=t-t_0$ the stopped formula gives
\[
 |\Gam(x,t)|\le K+\delta\,U_t,\qquad
 U_t=\sup_{[t_0,t]}\norm u_\infty<\infty .
\]
First let $\delta\downarrow0$ for fixed $x,t$. This bounds
$|\Gam|$ by $K$ on the entire open strip, even if $U_t$ grows
as $t\uparrow T_*$. For shorter horizons the survival and outer
exit contributions are bounded by $K$ times their probabilities.

\begin{lem}[Killed kernel]\label{nash}
The surviving density $k_v$ from a point satisfies
\[
 \norm{k_v}_1\le1,\qquad \norm{k_v}_\infty\le C v^{-3/2}.
\]
The constant is independent of the drift bound and the inner radius.
For starting points a fixed distance from the outer boundary, the
probability of exiting there by $h$ is at most
$C h^{1/4}+C e^{-c/h}$, where the first constant uses local energy.
\end{lem}
\begin{proof}
The drift $-u-2e_\rho/\rho$ is divergence free in three dimensions
on the truncated domain. In both forward and adjoint Dirichlet
energy identities the drift cancels. Positivity and the maximum
principle give $L^1$ contraction. Zero extension and a Fourier
split at frequency $H$ give
$\norm f_2^2\le C H^3\norm f_1^2+H^{-2}\norm{\nabla f}_2^2$.
Optimization yields Nash's inequality
$\norm f_2^{10/3}\le C\norm{\nabla f}_2^2\norm f_1^{4/3}$.
Integrating the differential inequality gives the $1$ to $2$ bound
$Cv^{-3/4}$. Duality and composition at the midpoint prove the claim.
On smooth domains the backward Dirichlet solution for a smooth
compactly supported terminal test is classical by the time regularity
above. Stopped It\^o identifies its initial value with the surviving
pairing. Continuity in the starting point thus passes the bounds
from smooth unit masses to a point mass. For a smooth exhaustion
from inside, exit times increase to the true exit time by compactness
of the path on each closed interval before exit. Monotone convergence on
nonnegative tests passes the bounds to the cylinder with corners.

Writing $\sigma$ for the stopping time, we have
\begin{equation}\label{exit}
 \E\int_0^{h\wedge\sigma}|u(X_v,t-v)|\dd v
 \le C\int_0^h v^{-1/4}\norm{u(t-v)}_6\dd v
 \le C h^{1/4}\norm u_{L^2_t L^6_x}.
\end{equation}
This uses interpolation of the kernel to $6/5$. The singular drift in
\eqref{radius} is inward. Apply the reflection principle to radial and
axial Brownian maxima and Markov's inequality to \eqref{exit}. At
points in the regular boundary strips one already has $|\Gam|\le C\rho$.
\end{proof}

\subsection{A Gaussian product inequality}\label{gaussian}
For finitely many centered Gaussian blocks $X_j$ with joint covariance
$\Sigma$ and diagonal blocks $\Sigma_j$, suppose
$\Sigma\le c\,\mathrm{diag}(\Sigma_j)$ in quadratic form order. Then
\begin{equation}\label{product}
 \PP\{X_j\in E_j\text{ for every }j\}
 \le\prod_j\PP(X_j\in E_j)^{1/c}.
\end{equation}
Indeed for positive smooth bounded functions bounded away from zero
let $U_j(s)=(P^{\Sigma_j}_{1-s}f_j^c)^{1/c}$, with $P_v^Q$ Gaussian
convolution of covariance $vQ$. Differentiate
$\E\prod U_j(s,\sqrt s X_j)$. Dividing the integrand by the product,
the Hessian terms cancel and the remaining term is the quadratic
form of $(\Sigma-c\,\mathrm{diag}(\Sigma_j))/2$ on the vector of
logarithmic gradients. Integration from zero to one followed by
approximation gives \eqref{product}. Degenerate covariances follow
by restriction to the Gaussian support or approximation in the
marginal measures.

Take $X(\ell)=B_{\ell^2}/\ell$. Its correlation at two lengths is
the ratio of the smaller to the larger. Group finite samples with
$\ell\in L[e^{-Dj-1},e^{-Dj}]$, $D>1$. The correlation in absolute
value between arbitrary linear combinations in groups $i$ steps
apart is at most $e^{1-Di}$. Indeed the white noise kernel for the
larger-time group is constant on the whole shorter interval. Its
restricted $L^2$ norm is bounded by that ratio times its full norm.
Cauchy--Schwarz and the row sum give
\[
 c=c_D=1+2e/(e^D-1)
\]
in \eqref{product}. For individual successive dyadic lengths one
can use $c=1+2\sum_{i\ge1}2^{-i}=3$.

In one unit interval of logarithmic lengths take $m=\lceil a^2\rceil$
points at spacing $1/m$, $a\ge2$. The probability that some $X<-a$
is at least $c a e^{-a^2/2}$. To see this, two samples $k$ steps
apart have correlation $e^{-k/m}$. Their joint lower tail is bounded
by the tail of their standardized sum at
$a\sqrt{2/(1+e^{-k/m})}$. The normal tail bounds obtained by
integrating on $[a,a+1/a]$ and by integration by parts give an
upper bound $C e^{-c k}\Phi(-a)$, with $\Phi$ the standard normal
distribution function. The second moment of the count is thus at
most a constant times its mean $m\Phi(-a)$. Cauchy--Schwarz proves
the lower estimate.

\subsection{The logarithmic window}
Write $U=\log(L/\rho)$, $j_0=\lceil C_1\log U\rceil$, and take
$j_0\le j\le U/(2D)$. Run to $h=L^2e^{-2Dj_0}$. With $C_1$ large,
outer exit costs $O(U^{-5})$. Survival to $h$ entails
\[
 X(\ell)>-(m_t(\ell)+\rho/\ell)/\sqrt2
\]
throughout the selected groups, by \eqref{radius}. Here
$\rho/\ell\le e^{1-U/2}$. For the largest sample time in the
first group one may use the limiting non-strict inequality, which
does not affect a finite Gaussian test. Under the first condition
of Theorem~\ref{mainC} a uniform upper bound on the squared
threshold in group $j$ is
\[
 a_j^2=2\log j+(1-\eps/2)\log\log j+C'_D
\]
for all large $j$, decreasing $\eps$ if necessary. The preceding
grid gives a sum of crossing probabilities at least
$c_{D,\eps}(\log U)^{1+\eps/4}$, since the summands dominate
$c j^{-1}(\log j)^{\eps/4}$ and the discarded initial sum is
$O((\log\log U)^{1+\eps/4})$. For the alternative with $C_0$ the
bound becomes $2\log j+\log\log j+C'_D-C_0/2$. Fix $D=2$. The
crossing sum is at least $c e^{C_0/4}\log U$ for sufficiently large
$U$. Choose $C_0$ large. By \eqref{product}, boundedness of
$\Gam$ and the outer exit estimate, both cases give
\begin{equation}\label{decay}
 |\Gam(t,\rho,z_3)|\le C(1+\log(L/\rho))^{-4}
\end{equation}
uniformly near the first possible singular time. The regular initial
strip covers times too early for the chosen horizon.

The coefficient $4$ has an exact meaning for this Brownian test.
For a constant threshold $a$ on a unit logarithmic interval, split
into $O(a^2)$ windows of length $a^{-2}$. On each one the reflection
principle with the smaller denominator bounds crossing by
$2\Phi(-ae^{-1/a^2})$. The resulting upper bound is
$C a e^{-a^2/2}$. Using the largest allowed thresholds with leading
coefficient $4+\eps$ makes the series of crossing probabilities
summable. With coefficients $4,2+\eps$ its sum up to $U$ is
$o(\log U)$. The increasing Brownian threshold events are positively
associated.
For finite grids interpolate from independent groups to the actual
covariance. The derivative of the expectation of a product of smooth
increasing group functions is a sum of nonnegative cross terms
because the cross covariances are nonnegative. Approximate indicators
and then use dense grids for continuous windows. Thus the survival
probability for the worst thresholds is at least the product of
the individual probabilities, using adjacent unit windows and their
minimum thresholds. This limits the decay derivable from these
necessary Brownian events alone. It gives no converse regularity
criterion for the equation.

\subsection{Tilting the drift}
First assume \eqref{inward} with $q>3$. On a backward segment
$[\ell^2,4\ell^2]$ condition on the
live starting position with $R_{\ell^2}/\ell=x$. Count outer exits
as deaths for now. Then
\begin{equation}\label{moment}
 \E[\ind_{\rm live}R_{4\ell^2}/(2\ell)]\le x/2+B,
 \qquad B=C_q(1+B_q).
\end{equation}
Indeed the expected inward part at elapsed segment time $v$ costs
at most $C_q v^{-3/(2q)}\norm{b_-}_{q,\infty}$ by integrating
$\min(1,\norm{k_v}_\infty|\{b_->\lambda\}|)$ in $\lambda$.
On each dyadic subinterval of $(0,3\ell^2]$ with length comparable
to $v$, \eqref{inward} bounds the time integral of the norm by
$B_q |I|^{(1+3/q)/2}$. Thus the costs sum to $C_q B_q\ell$.
To justify this use of the time hypothesis, an elapsed segment
$[v,2v]$ starting after $\ell^2$ corresponds to a window of
length $v$ ending at $t-\ell^2-v$. Hence the summand before
normalization is at most $C_q B_q v^{1/2}$. Uniformity in the
top time matters. Use the stopped Brownian martingale in
\eqref{radius} and discard the nonnegative radii on killed paths
to obtain \eqref{moment}.

Add inward drift $-H e_\rho/\ell$, $H\ge1$, on this segment.
The new killed density satisfies
\begin{equation}\label{tilt}
 \norm{k_v^H}_\infty\le C(v^{-1/2}+H/\ell)^3 .
\end{equation}
For $Y_a=\int k^a$, $a=2,4,\ldots$, test the density equation by
$k^{a-1}$. Integrate the new drift against the gradient of
$k^{a/2}$ and apply Young's inequality. The original drift cancels.
Thus
\[
 Y_a'+c\norm{\nabla k^{a/2}}_2^2\le C a^2(H/\ell)^2 Y_a,\qquad
 \norm{\nabla k^{a/2}}_2^2\gtrsim Y_a^{5/3}/Y_{a/2}^{4/3}.
\]
Fix $v$ and put $v_j=(1-2^{-j})v$. With $a=2^j$ bound $Y_{a/2}$
by its supremum on $[v_{j-1},v]$. Above twice the equilibrium
height integrate the negative $5/3$ power differential inequality.
Below it the same height is a barrier. Consequently
\[
 \sup_{[v_j,v]}\norm k_a\le
 [C(2^j/v+a^2H^2/\ell^2)^{3/2}]^{1/a}
 \sup_{[v_{j-1},v]}\norm k_{a/2}.
\]
Start with mass at most one. Since $\sum_{j\ge1}2^{-j}=1$ and
$\sum_{j\ge1}j2^{-j}=2$, multiplication gives \eqref{tilt}.
The preceding dyadic integration now gives expected inward
displacement at most $C_q B_q(1+H)^{3/q}\ell$ from the original flow.

When $x\le8B$ choose $H=C'_q(1+B_q)^{q/(q-3)}$ large enough that
$8B\le H/2$ and this last expectation is at most $H\ell/8$.
With probability at least $1/2$ under the tilt, both the integrated
inward part and the signed final Brownian displacement are at most
$H\ell$ each, by Markov and the normal tail. Survival would give
a negative radius because of the extra $-3H\ell$. For precision,
on the original stopped path set
$\theta_v=-H e_\rho(X_v)/(\sqrt2\ell)$ until killing and zero
afterwards on the segment. For the driving three-dimensional
Brownian motion $W$ the density of the tilted law is
\[
 Z=\exp\left(\int\theta_v\cdot dW_v-\tfrac12\int|\theta_v|^2\dd v\right).
\]
The integrand is bounded for fixed $\ell,H$. Under this law
$W-\int\theta_v\dd v$ is Brownian, so the added radial displacement
has the stated negative sign. Since $\int|\theta_v|^2\dd v\le3H^2/2$,
factoring out the compensated exponential with integrand $2\theta$
gives $\E Z^2\le e^{3H^2/2}$. Thus
$1/2\le\E[Z\ind_{\rm death}]\le e^{3H^2/4}\PP({\rm death})^{1/2}$.
We may take $\pi=\frac14 e^{-3H^2/2}$. The estimate is uniform
as the inner radius decreases.

Set $\nu=\pi/(4B)$. For $x\le8B$ the expected live weight
$1+\nu R_{4\ell^2}/(2\ell)$ is at most $1-3\pi/4+\nu x/2$,
and for $x>8B$ it is at most $1+\pi/4+\nu x/2$. Both are at most
$(1-\pi/4)(1+\nu x)$. Start at $\ell=\rho$ with the initial
first moment on $[0,\rho^2]$ bounded by the same kernel argument.
Double $\ell$ up to order $\sqrt{\rho L}$. The survival probability
is at most $C(\rho/L)^{c\pi}$. Adding \eqref{exit} leaves a positive
power, which implies \eqref{decay}. At $q=3$ the cost of this
constant magnitude tilt is linear in $H$, preventing absorption
for general $B_q$.

\subsection{The weak cubic endpoint}\label{endpt}
At $q=3$ Lebesgue differentiation of time averages gives
$\esssup_t\norm{b_-(t)}_{\wk3}\le B_3=:M_3$, and conversely.
The proof of \eqref{moment}, including the initial first moment
bound, still applies with $B=C(1+M_3)$. It remains to obtain a
uniform killing probability for $x\le8B$. We use a divergence-free
tilt until release and estimate the subsequent drift in mean.

In units of length $\ell$ and time $\ell^2$ the segment has
duration three. Reset its clock to zero, writing
\[
 u_\ell(y,v)=\ell u(\ell y,t-\ell^2(1+v)),\quad
 b=-u_\ell-2e_\rho/\rho,\quad b_-=\max\{-u_\ell^\rho,0\}.
\]
Thus $\norm{b_-}_{\wk3}\le M_3$ almost everywhere in time.
Fix $H$ and $0<a<1/4$ to be chosen in that order, and take
$\delta'=\delta/\ell<a/2$. Work first in a smooth member $D$ of
an inner exhaustion of the rescaled truncated cylinder containing
the starting point. Write $\sigma$ for exit and freeze the position
there. Put
\[
 \tau=1\vee\big(\sigma\wedge 2\wedge\inf\{v\ge1:R_v\le a\}\big),
 \qquad E=\{\sigma>\tau,\ R_\tau\le a\}.
\]
Continuity gives a stopping time $\tau$ and $E\in\mathcal F_\tau$.
Add $-H e_\rho/\rho$ only on $(1,\tau]$. This interval is empty
on paths killed by time one or already at radius at most $a$ then.
A live path missing the target by time two reverts to the original
drift then and does not count towards $E$.

The exponential change of law above, with $\theta$ equal to the
added drift divided by $\sqrt2$, is valid since the drift increment
is predictable and bounded by $H/a$. The law $\mathbb Q$ agrees
with the original law on $\mathcal F_1$. Under $\mathbb Q$ let
$B_v$ be the integral against $W-\int\theta\dd v$ of the unit radial
direction, continued with a fixed unit vector after exit. Its
quadratic variation is $v$, so it is Brownian in the full driving
filtration. Up to exit \eqref{radius} now has the additional term
$-H\int_0^v\ind_{\{1<s\le\tau\}}R_s^{-1}\dd s$.

Let $f_1$ be the surviving density at time one. Lemma~\ref{nash}
bounds its mass and supremum uniformly. On $1<v<2$ the paths
still under the tilt have density $k$ given by the homogeneous
forward Dirichlet problem in $D\cap\{\rho>a\}$ with drift
$b-H e_\rho/\rho$ and initial data the restriction of $f_1$.
Indeed, until exit from this open set the added field is fixed
as a function of position. Use the same inner exhaustion argument
as in Lemma~\ref{nash}, with weak compactness for the zero-extended
gradients. No trace compatibility at time one is needed for
$L^2$ data. Since the drift is divergence free there, the
maximum principle and energy identity give, after zero extension,
\[
 \sup_{1<v<2}(\norm k_1+\norm k_\infty)+
 \int_1^2\norm{\nabla k}_2^2\dd v\le C.
\]
Until either release or death the expected integral of $b_-$ through
time two is at most $CM_3$. Indeed the kernel argument for
\eqref{moment} gives $CM_3 v^{-1/2}$ before time one and $CM_3$
thereafter using $k$. With probability at least
$3/4$, the sum of $x$, $\sqrt2\sup_{v\le2}|B_v|$ and this stopped
integral is at most $R_*=C_*(1+M_3)$ by Markov's inequality.
Take $H=2R_*^2$. A path on this event still under the changed drift
through time two would have $R_v\le R_*$ throughout and hence
$R_2\le R_*-H/R_*<0$. Consequently
$\mathbb Q(\sigma\le\tau)+\mathbb Q(E)\ge3/4$.

Extend $k$ by zero for $v>2$. On the \emph{whole} domain $D$
for $1<v<3$ consider the equation
\begin{equation}\label{release}
 \partial_v f-\Delta f+\diver(b f)
     = H\diver(k e_\rho/\rho),\qquad f|_{\partial D}=0 .
\end{equation}
For fixed $a$ we have $k/\rho\in L^2$, so the Dirichlet problem
with data $f_1$ has a unique solution
$f\in C([1,3];L^2)\cap L^2([1,3];H^1_0)$ by the energy method.
We claim that $f_v$ is the density of all live paths. For
$\xi\in C^\infty_c(D)$ solve
$\partial_s\phi+\Delta\phi+b\cdot\nabla\phi=0$ with zero boundary
values and $\phi_v=\xi$. Stopped It\^o and testing \eqref{release}
respectively give
\[
 \E_{\mathbb Q}[\ind_{\{\sigma>v\}}\xi(X_v)]
 =\la f_1,\phi_1\ra-H\int_1^v\la k e_\rho/\rho,\nabla\phi\ra\dd s
 =\la f_v,\xi\ra .
\]
In the stochastic calculation the same test is used across
$\tau$, so the endpoint terms at release cancel pathwise.
This includes any mass released at times one and two. The
diffusive flux lost from $k$ at $\rho=a$ is internal to the
live population. Only the extra drift acts on $k$ in this
identity, with no surface term since $k$ has zero trace there.

For almost every time and almost every radial line the zero
extension of $k$ vanishes at $a$. For $a<r<1$,
\[
 |k(r)|^2\le\log(r/a)\int_a^r|\partial_\rho k|^2\rho\dd\rho .
\]
Integrate in $\dd r/r$, the angle and the axial variable. Beyond
radius one use the $L^2$ bound. Thus
$\norm{k/\rho}_{L^2_{v,x}}\le C(1+|\log a|)$.
Testing \eqref{release} with $f$, using solenoidality and Sobolev
on the zero extension, yields
\[
 \norm f_{L^2([1,3];L^6)}\le C[1+H(1+|\log a|)]=:J_a .
\]

Restrict the occupation measure of live paths to $E$ and
$\tau\le v\le\tau+a^2$. Its space-time density $g_v$ satisfies
$0\le g_v\le f_v$ and $\int_1^3\norm{g_v}_1\dd v\le a^2$
by the pathwise window length. This uses no density bound
conditional on a release time or position.
Lorentz H\"older and interpolation give
\begin{align*}
 \E_{\mathbb Q}\left[\ind_E
   \int_\tau^{(\tau+a^2)\wedge\sigma} b_-(X_v)\dd v\right]
 &\le CM_3\int_1^3\norm{g_v}_1^{3/5}\norm{g_v}_6^{2/5}\dd v\\
 &\le CM_3 a^{6/5}J_a^{2/5}=o(a).
\end{align*}
Here the integral is taken to be zero off $E$ and the time argument
of $b_-$ is suppressed. The spatial bound
follows by splitting the $L^{3/2,1}$ integral where the $L^1$ and
$L^6$ distribution estimates agree. The last estimate uses time
exponents $5/3,5,5$ including the constant function.

Since $\tau\le2$, optional sampling of
$\exp(i\lambda B_v+\lambda^2v/2)$ at $\tau$ and $\tau+a^2$ gives
\[
 \mathbb Q\{\sqrt2(B_{\tau+a^2}-B_\tau)\le-3a\mid\mathcal F_\tau\}
 =p_*:=\Phi(-3/\sqrt2)>0 .
\]
On $E$ this increment forces death unless the preceding integral
exceeds $a$, since otherwise survival gives
$R_{\tau+a^2}\le a-3a+a<0$. Choose $a$ so small that the
\emph{unconditional} probability of the exception on $E$ is at
most $p_*/4$ by Markov's inequality. Thus
\[
 \mathbb Q(\sigma\le3)\ge
 \mathbb Q(\sigma\le\tau)+p_*\mathbb Q(E)-p_*/4\ge p_*/2 .
\]
Since $\int|\theta|^2\dd v\le H^2/(2a^2)$, the second moment of
the change of law under the original measure is at most
$\exp(H^2/(2a^2))$. Cauchy--Schwarz gives a killing probability
under that measure of at least
\[
 \pi=(p_*/2)^2\exp(-H^2/(2a^2)).
\]
This bound depends only on $M_3$. Under the original law the
events of exit by time three decrease along the exhaustion to
exit by time three from the truncated cylinder. Thus the estimate
passes to that cylinder before we iterate the live weights.
For a starting radius $\rho$ take $\delta<a\rho/2$ once, since
every segment has $\ell\ge\rho$. At fixed $t<T_*$ the term
$\delta U_t$ then vanishes as $\delta\downarrow0$, while the
survival and outer exit bounds are uniform. This proves
\eqref{decay} without defining a diffusion on the axis.

\subsection{Returning to the local equation}
All energy tests below are on $[t_0,t]$, with bounds independent of
$t<T_*$.
On the meridian let $\partial_\rho\psi=\rho u^z$,
$\partial_z\psi=-\rho u^\rho$, $\psi(0,z)=0$, writing $z$ now
for axial coordinate. Compatibility is divergence freedom. Cut off
$\psi$ and $u^\theta$ with the same smooth axisymmetric function,
one on the interior and with derivatives supported on regular strips.
Recover the meridional field from the cut stream function. This gives
a compactly supported solenoidal extension $U$. On the strips compute
$\psi$ by integration from an axis point on a cap along the connected
regular collar. Consequently its spatial derivatives are bounded and
their time derivatives integrable without differentiation through
the core. At the axis
$\psi/\rho^2=\int_0^1 s u^z(s\rho,z)\dd s$ is smooth. Use the
rotation-averaged pressure times the same cutoff. The resulting force
$F$ is supported on the collar with all fixed spatial derivatives in
$L^1_t L^\infty_x$ by the pressure decomposition and the equation
there. The extension retains energy and \eqref{decay}.

Put $J=-\partial_z U^\theta/\rho$,
$\Om=(\curl U)^\theta/\rho$ and $h=U^\rho/\rho$. We record the
identities behind \cite[Lemmas 2.1--2.2]{Pal}. Solenoidality gives
$\partial_z\Om=\Delta h+2\partial_\rho h/\rho$. Pairing with $-h$
gives
\[
 \norm{\nabla h}_2^2+2\pi\int h(0,z)^2\dd z=\int \Om\partial_z h .
\]
In squaring the equation the mixed integral has the sign
\[
 \int(\Delta h)\partial_\rho h/\rho
 =2\pi\int |\partial_\rho h|^2\rho^{-1}\dd\rho\dd z
   +\pi\int|\partial_z h(0,z)|^2\dd z\ge0 ,
\]
by radial and axial integration using $\partial_\rho h(0,z)=0$.
Thus $\norm{\nabla h}_2\le\norm\Om_2$ and
$\norm{\nabla^2 h}_2=\norm{\Delta h}_2\le\norm{\partial_z\Om}_2$.
The new vorticity
sources $(\curl F)^\rho/\rho,(\curl F)^\theta/\rho$ have $L^2$
norms bounded by an $L^1_t$ function $f_0$ since their numerators
vanish on the axis. In the energy of $J,\Om$ the transport terms
cancel and the radial diffusion adds a nonnegative axis term.
The swirl term in the $\Om$ equation is
$\partial_z(U^\theta/\rho)^2=-2U^\theta J/\rho$. In the $J$
equation integrate $(\om^\rho\partial_\rho+\om^z\partial_z)h$
against $J$ using $\om^\rho=-\partial_z U^\theta$ and
$\rho\om^z=\partial_\rho(\rho U^\theta)$. Mixed derivatives of
$h$ cancel. Thus the two nonlinear costs are bounded by
\[
 C\int |U^\theta|\,|J\Om|/\rho+
 C\int |U^\theta|\,|\nabla J|\,|\nabla h| .
\]
For any $\eta>0$ one has
\[
 \int (|U^\theta|/\rho+|U^\theta|^2) f^2
 \le\eta\norm{\nabla f}_2^2+C_\eta\norm f_2^2 .
\]
Near the axis \eqref{decay} bounds the weight by an arbitrarily small
multiple of $\rho^{-2}\log^{-2}(L/\rho)$. Apply a fixed radial
cutoff and use $v=\log(L/\rho)$ in the radial integral. Integration
by parts gives $\int g^2/v^2\le4\int |g'|^2$ for the resulting
function vanishing at the lower cutoff. Away from the axis bounded
angular momentum suffices. Apply the form bound also to components
of $\nabla h$ after Young's inequality in the second integral.
For $Y=\norm J_2^2+\norm\Om_2^2$ we obtain
\[
 Y'+c(\norm{\nabla J}_2^2+\norm{\nabla\Om}_2^2)
 \le CY+C\sqrt Y f_0(t).
\]
First integrate for $\sqrt{1+Y}$ and then for $Y$. This controls the
supremum and the integrated dissipation.

Fourier splitting and Cauchy--Schwarz give
$\norm h_\infty\lesssim\norm{\nabla h}_2^{1/2}\norm{\nabla^2 h}_2^{1/2}$,
hence $h\in L^1_t L^\infty_x$. Multiply the swirl equation by
$|U^\theta|^2U^\theta$. The growth rate is bounded by $|h|$, the
term $-U^\theta/\rho^2$ is dissipative and $F\in L^1_tL^4_x$.
It follows that $U^\theta\in L^\infty_t L^4_x$. The meridional
field has curl $\rho\Om e_\theta$ of bounded $L^2$ norm by compact
support. Solenoidality and energy thus give $L^\infty_t H^1_x$,
hence also $L^\infty_t L^4_x$. In the original inner cylinder
$C_x(r)\lesssim r^{3/4}\norm u_{L^\infty_t L^4_x}^3\to0$.
Iteration of \eqref{press} gives $P_x(r)\to0$. Small-data regularity
excludes the first singular point and proves Theorem~\ref{mainC}.

\section{A quantitative test on the rotation average}\label{quant}
Rescale to $Q_1$ at any sufficiently small radius. By
Lemma~\ref{controls}, \eqref{K} holds on a fixed enlargement
at all centers and earlier tops below. A polynomial cost means
$C(1+M)^A$ with absolute constants. We write $P$ for such costs
until fixing a common majorant $K$.

\subsection{Short windows under the weak cubic hypothesis}
For \eqref{W} we will need a regular spherical boundary and a regular
time slice. Fix $z=\chi u$ with a radial cutoff supported in
$B_1$ and equal to one on $B_{7/8}$. On any interval $I$ of
length $\ell^2$ in $[-3/4,0]$ we have
\begin{align}
\int_I\norm{\nabla z}_2^2&\le P\ell,\qquad
 \norm{z(t)-z(t')}_2\le P|t-t'|^{1/4},\notag\\
 \int_I\norm{u(t)}_{L^\infty(B_{7/8})}\dd t&\le P\ell .\label{shortsup}
\end{align}
The first two follow from \eqref{short} and \eqref{mod} on
nested fixed cutoffs. Their proofs use only the upper estimates
from \eqref{K}, \eqref{loc}, \eqref{W} and the local energy
identity, with polynomial constants. In particular \eqref{mass} is unnecessary.
To prove the last, let $a=\zeta u$ on
a slightly larger support. For inhomogeneous dyadic frequencies,
\begin{equation}\label{bil}
 \sum_{N\ge1}N^{-1}\norm{P_N^{\,*}(a\otimes a)}_\infty
 \lesssim\norm a_{H^1}^2 .
\end{equation}
Here $P_N^{\,*}$ denotes a smooth band at frequency $N$, with the
lowest one a ball. Write $c_j=2^j\norm{a_j}_2$. For $i<j-3$ the
output has $N\asymp2^j$ and Bernstein on both inputs costs
$C2^{-(j-i)/2}c_i c_j$. For $i=j+O(1)$ use $L^1$ to $L^\infty$
on the output to pay $CN^2 2^{-2j}c_i c_j$ for $N\lesssim2^j$.
Geometric summation proves \eqref{bil}.

Start the heat formula at the left end of $I$, using
\eqref{mod}. Frequencies $N\le1/\ell$ cost $CM\ell$ by weak
cubic Bernstein on $z$. The higher free bands cost
$CM\sum_{N>1/\ell}N^{-1}$. For the divergence terms in
\eqref{loc}, time integration of the differentiated heat kernel
first in output time costs $CN^{-1}$. Split smooth coefficients
at $N/32$. With low coefficients one can localize the stress to
an enlarged annulus, where the Riesz kernels are integrable.
Thus \eqref{bil} applies and
$\int_I\norm a_{H^1}^2\le P\ell$ by the first bound.
The high coefficient tails are $O_j(N^{-j})$ in supremum,
paying the Bernstein cost $CN^2$ from weak $3/2$.
Linear divergence terms cost $CN^{-1/2}\norm a_{H^1}$ per band.
Sum and use Cauchy--Schwarz in time. Undifferentiated terms
gain one more power. For $G$ the integrated cost is at most
$CP\ell^{2/3}\sum_{N>1/\ell}N^{-2}$ by the harmonic bound in
$L^{3/2}_t L^\infty_x$. This proves \eqref{shortsup}.

\subsection{A regular shell and a time selection}\label{shell}
For tops in $B_{3/4}\times[-1/2,0]$ and radii $\lambda\le1/64$
call a backward cylinder bad if its cubic quantity is at least
$d_0$. Use one smooth radial multiplier $S_H$ with symbol
$m(\xi/H)$, equal to one on the unit ball in its argument
and zero outside twice that ball. For some polynomial $P_0\ge2$,
on every bad cylinder $Q$ under \eqref{W} we have
\begin{equation}\label{bad}
 \iint_Q |(S_{P_0/\lambda}-S_{1/(P_0\lambda)})z|^2
 \ge P_0^{-1}\lambda^3 .
\end{equation}
Indeed, after rescaling, the $10/3$ norm is $O(K_0^{1/2})$
by energy. Interpolation to $3$ with weights $1/6,5/6$ on
$2,10/3$ gives squared mass at least $c d_0^4 K_0^{-5}$.
The low pass has supremum at most $CM/(P_0\lambda)$. For the high
tail localize first to twice the ball, with cutoff one on three
halves of the ball. Its squared error is at most
$C K_0\lambda^3/P_0^2$ by the gradient estimate including the
derivative of the cutoff. The exterior part of the smooth convolution
costs $C_J M P_0^{-J}/\lambda$ on the inner ball by the weak cubic
bound and kernel decay. Taking $P_0$ large proves \eqref{bad}.

For each small dyadic $\lambda$ take a maximal disjoint family of
$n_\lambda$ bad cylinders. Fixed enlargements, symmetric in time,
cover all bad centers. Plancherel and \eqref{bad} give
\begin{align*}
 \sum_\lambda n_\lambda\lambda
 &\le P_0\sum_\lambda\lambda^{-2}
 \int_{-3/4}^0\norm{(S_{P_0/\lambda}-S_{1/(P_0\lambda)})z}_2^2\\
 &\le C P_0^3\int_{-3/4}^0\norm{\nabla z}_2^2 .
\end{align*}
Only $\lambda|\xi|\in[1/P_0,2P_0]$ contribute, so the weighted
sum at each frequency is bounded by $CP_0^2|\xi|^2$.
Among polynomially many dyadic scales one therefore has
$C n_\lambda\lambda<1/100$, with $\lambda\ge e^{-P}$. The
left side bounds the total length of the projected radial
intervals. Choose $a\in[1/2,2/3]$ outside them. Every top on
$|x|=a$ is good. The smaller cylinders of Lemma~\ref{controls}
give a regular collar of width $b_0\lambda/4$ and speed
at most $c_0/(b_0\lambda)$ on $[-1/2,0]$.

For any window of length $d^2$ in $[-1/2,0]$ use just
$\lambda=d/P_1$, with $P_1$ a large polynomial.
The band symbol has modulus at most $CP_0\lambda|\xi|$.
For disjoint bad cylinders with tops in the window,
\eqref{bad} and \eqref{shortsup} on the interval extended
left by $\lambda^2$ give $n_\lambda\lambda\le CP_0^3 P d$.
The enlarged time projections have total length at most
$CP_0^3 P d\lambda<d^2/10$, including an extra $\lambda^2$ on
either side, on choosing $P_1$ after $P_0,P$. A point of the
middle half outside them has a whole time neighborhood of
good centers. By Lemmas~\ref{controls} and \ref{analytic} there
is a band of length at least $d^2/P$ with
$|\nabla^j u|\le P d^{-1-j}$ on $B_{3/4}$ through order ten,
with the last $P$ allowed to depend polynomially on $P_1$.

Under \eqref{T} the only initial derivative estimate is
\begin{equation}\label{tempder}
 |\nabla^j u(x,t)|\le K(-t)^{-(1+j)/2},\qquad
 0\le j\le10,\quad x\in B_{2/3},\quad -1/4<t<0 .
\end{equation}
Use a backward cylinder of radius $c\sqrt{-t}$, \eqref{K} at twice
that scale and Lemma~\ref{analytic} after rescaling. Now fix one
polynomial $K\ge100$ dominating $M,K_0,b_0^{-1},d_0^{-1}$,
$24$ times the costs above and the order ten interior constants
for speed at most one after rescaling. Use $K$ large enough for a collar of
width $e^{-2K}$ and speed at most $e^{2K}$ under \eqref{W}.

\subsection{Small error in the averaged equation}
Rotate coordinates so the selected axis is vertical.
Write $w=\Pi_e u$, $v=u-w$, $D_e=\norm v_{L^2(Q_1)}$. The averaged
equation has force $h=-\diver\Pi_e(v\otimes v)$, with the tensor
action rotating both indices. The cross terms vanish because $w$
is invariant and $\Pi_e v=0$. Choose the following parameters.
\begin{align*}
 \text{Under (T)}\quad
 &\pi_* =e^{-10(1+M)^2},\qquad
 k=\lceil10^6\pi_*^{-1}(1+\log K)\rceil,\\
 \text{under (W)}\quad
 &\pi_* =e^{-10(1+K)^2},\qquad
 k=\lceil10^8\pi_*^{-1}(1+\log K)\rceil .
\end{align*}
Set $s=2^{-4k}, b=s^{1/2},a_0=s^{1/4}$. Suppose $D_e\le s^{20}$.
Under \eqref{T} use $d=s^{3/4}$ and center $y=0$.
Under \eqref{W} use $d=K^{24}s$ and the center selected below.

In the latter case start in the first half of a regular time band
selected in $[-1/3,-1/4]$. Its remaining length is at least $1/K$
by choice of $K$. In $\overline B_a$
the first singular time from this start exists by compactness,
relative closedness and singularity at the origin. On each earlier
closed strip the maximum speed is continuous, initially polynomial.
If it stayed below $1/s$ up to that time, the collar would give
bounded backward cylinders even at the boundary, a contradiction.
Let $t_*$ be the first time the maximum reaches $1/s$ and choose
a maximizer $x_*$. Since $e^{2K}\ll s^{-1}$, the maximizer lies
beyond the collar. On $[t_*-2a_0^2,t_*]$ the interior estimates
at radius $s$ give $|\nabla^j u|\le K s^{-1-j}$ in $B_a$
through order ten. The collar allows these cylinders to cross
the sphere and $2a_0^2+s^2<1/K$ keeps them after the start.
Apply \eqref{shortsup} on the last $s^{12}$ units of time.
Indeed the radial cutoff commutes with $\Pi_e$,
and the $L^2$ time modulus controls the difference between the
last slice and its time average. Cauchy--Schwarz on the average
gives the first term in
\[
 \norm{v(t_*)}_{L^2(B_a)}\le s^{-6}D_e+2K s^3.
\]
If $|v(x_*,t_*)|\ge1/(4s)$, the gradient bound gives squared mass
at least $c s/K^3$ on a ball of radius $cs/K$, a contradiction.
Hence $|w(x_*,t_*)|\ge3/(4s)$. The same bound holds around its
circle of rotation. In its $cs/K$ neighborhood the speed of $w$
is at least $1/(2s)$. On $B_a$ the equivalent weak cubic norm
$\sup_F |F|^{-2/3}\int_F |u|$ contracts under rotation average,
also at $t_*$ by \eqref{mod}. If $\rho_*=|x_*'|>K^8s$, disjoint
balls along this circle give volume $\gtrsim\rho_*s^2/K^2$
exceeding $CM^3s^3$. Hence $\rho_*\le K^8s$.
Take $y$ to be the projection of $x_*$ onto the axis. The ball of
radius $2e^{-3K}$ there fits inside the regular working region
since $s\ll e^{-100K}$ and the maximum lies beyond the boundary strip.

For \eqref{T} on $[-1/4,-s^2]$ in $B_{1/2}$, and for \eqref{W}
on $[t_*-2a_0^2,t_*]$ in $B_{e^{-3K}}(y)$, we have
\begin{equation}\label{errforce}
 \int \norm h_{C^2}\dd t\le CK s^{-11}D_e\le CK s^9.
\end{equation}
Write $f=\eta v$ with $\eta$ an invariant cutoff equal to one
on the stated ball and supported in the larger controlled ball.
Since $|\nabla^j\eta|\le C_js^{-j}$, we have
$\norm f_{H^{10}}\le CK s^{-11}$ by Leibniz. Now
$\norm h_{C^2}\lesssim\norm f_{C^3}^2\lesssim
\norm f_2\norm f_{H^{10}}$ by Sobolev and interpolation, so
Cauchy--Schwarz in time gives \eqref{errforce}.

\subsection{The early endpoint of the diffusion}
Under \eqref{T} take $s^2\le-t\le d^2$, under \eqref{W} take
$t_*-2d^2\le t\le t_*$. Start within $B_b(y)$ and run the angular
momentum diffusion for $w$ back by $a_0^2$, stopping at a positive
inner radius or at the boundary of the respective ball in
\eqref{errforce}. The ball under \eqref{W} is centered on the axis
at $y$. On both balls the drift is divergence free off the
axis. In \eqref{angular} the averaged pressure drops out and the
source $\rho h^\theta$ costs $CKs^9$. On a window of length
$\ell^2$ the integral of the ordinary drift supremum is at most
$2M\ell$ under \eqref{T} or $K\ell$ by \eqref{shortsup}, since
rotations preserve these balls. Continue the radial Brownian
motion after killing as in Section~\ref{swirl}. Reflection on
the radial and axial coordinates bounds outer exit by
$C\exp(-c R_0'^2/a_0^2)$ with $R_0'=1/2$ or $e^{-3K}$ respectively.
Boundary angular momentum is at most $CK/s$.

At $\ell=b,2b,\ldots,a_0$ survival requires that the standardized
Brownian variables exceed $-(1+2M)/\sqrt2$ or $-(1+K)/\sqrt2$.
Integrating the normal density for one unit beyond the positive
threshold shows the lower tail in each case is at least $\pi_*$.
There are at least $k$ observations. By \eqref{product} with $c=3$
the survival probability is at most $e^{-\pi_* k/3}$.

At elapsed time $a_0^2$ the radius on live paths is bounded by
$b+\sqrt2 |B_{a_0^2}|+2Ka_0$, with fourth moment at most $CK^4a_0^4$.
Under \eqref{T} the endpoint speed is at most $M/a_0$. Cauchy--Schwarz
gives an early contribution $CK^2 e^{-\pi_*k/6}$.
Under \eqref{W}, use Lemma~\ref{nash} for the averaged drift.
The live mass where $|w|>H$ is bounded by
$\min(1,CM^3 a_0^{-3}H^{-3})$. Integrating against $2H\dd H$
gives
\[
 \E[\ind_{\rm live}|w(X_{a_0^2},t-a_0^2)|^2]\le CM^2 a_0^{-2}.
\]
H\"older with exponents $2,4,4$ gives $CK^2 e^{-\pi_* k/12}$.
The distinction is important because the first-height bound alone
would leave an uncompensated power of $1/s$. Removing the inner
cutoff for each fixed starting time and combining the estimates gives
\begin{equation}\label{smallgamma}
 \sup|\rho w^\theta|\le\delta,\qquad
 \delta=K^{-200}\ \text{under (T)},\quad
 \delta=K^{-1000}\ \text{under (W)} .
\end{equation}
Indeed $\pi_* k$ dominates $10^6(1+\log K)$ in both cases and the
exit term absorbs $s^{-1}$ even for the smaller working ball under
\eqref{W}.

\subsection{A five-dimensional heat equation}
Put $g=w^\theta/\rho$, $\Om=(\curl w)^\theta/\rho$, and denote
the axial variable by $z$. Write $\lambda=\sqrt{-t}$ under \eqref{T}
and $\lambda=s$ under \eqref{W}. On $B_{b/2}(y)$,
\begin{equation}\label{splitg}
 |g|\le CK\delta^{1/3}\lambda^{-2},\qquad
 |\partial_z g|\le CK\delta^{1/6}\lambda^{-3}.
\end{equation}
For $\rho\ge\delta^{1/3}\lambda$ divide \eqref{smallgamma} by
$\rho^2$. Below that radius compare the radial average of
$\partial_\rho w^\theta$ with the average at the dividing radius.
The error is at most $CK\delta^{1/3}\lambda\lambda^{-3}$.
Use this argument first on $B_{3b/4}(y)$. The corresponding average
for $\partial_z^2g$ is bounded by $CK\lambda^{-4}$ by three
derivatives of the velocity. An axial difference of step
$\delta^{1/6}\lambda$ proves the second bound on the smaller ball.

Taking angular vorticity and dividing by $\rho$ cancels its stretching
term with radial transport of the divisor. The centrifugal term
contributes $\rho^{-2}\partial_z(w^\theta)^2$, giving
\begin{equation}\label{omega}
 (\partial_t+w^\rho\partial_\rho+w^z\partial_z
 -\partial_\rho^2-3\rho^{-1}\partial_\rho-\partial_z^2)\Om
 =\partial_z(g^2)+(\curl h)^\theta/\rho .
\end{equation}
Regard $\rho$ as the length of $Y\in\R^4$. The radial second order
terms are precisely the Laplacian in $Y$. The five-dimensional
transport coefficient on the left is
\[
 (Y w^\rho(|Y|,z)/|Y|,w^z(|Y|,z)).
\] An odd smooth radial
component divided by its radius is smooth and even, by Taylor's
formula at the axis. The same holds for $\Om$. The angular component
of $\curl h$ vanishes on the axis and its quotient costs
$C\norm h_{C^2}$. The backward diffusion uses the negative of
the displayed vector. Its drift has no axis singularity. Only
bounded displacement is used, with no solenoidality in five
dimensions.

Under \eqref{T} run backwards in $B_{b/2}(y)$ from $B_{b/4}(y)$
to $-d^2$ from any time in $[-d^2,-s^2]$. Under \eqref{W}
start at $t_*$ and run back to a good time
$t_0\in[t_*-2d^2,t_*-d^2]$ from Section~\ref{shell}. All of
$[t_*-2d^2-a_0^2,t_*]$ lies in the controlled strip since
$2d^2<a_0^2$ and $2a_0^2<1/K$. Under \eqref{W} the good time
thus costs scale $d$, and \eqref{shortsup} applies with
$\ell=\sqrt2 d$. The lifted drift has norm at most $|w|$.
In both cases drift displacement is at most $2Kd\ll b/8$. The reflection
principle on the five coordinates bounds exit by $20e^{-c b^2/d^2}$.
The early bound for $\Om$ is $CK d^{-3}$ by the second derivative
estimate at that time. The lateral bound is $CKs^{-3}$.
Under \eqref{T} use
$s^3\int_{s^2}^{d^2}\tau^{-5/2}\dd\tau\le2/3$ in \eqref{splitg}.
Under \eqref{W} integrate $s^{-5}$ over at most $2d^2$.
The representation for \eqref{omega} and \eqref{errforce} give
\begin{align*}
 s^3\sup|\Om|
 &\le CK\{(s/d)^3+e^{-cb^2/d^2}+s^{12}\}
       +CK^2\delta^{1/2} F_*,\\
 F_*&=1\ \text{under (T)},\qquad F_*=(d/s)^2\ \text{under (W)} .
\end{align*}
This is at most $K^{-80}$ under \eqref{T} throughout the indicated
interval, and $K^{-65}$ at $t_*$ under \eqref{W}. In the latter
case the initial term costs $CK^{1-72}$ and the source from swirl
costs $CK^{2+48-500}$.

\subsection{Recovering the meridional velocity}
The meridional field $w_m$ has divergence zero and curl
$\rho\Om e_\theta$. On $B_{Ls}(y)$ apply the gradient of the Newton
kernel to a cutoff of this curl. The potential is bounded by
$CLs\norm{\curl w_m}_\infty$ by radial integration. Subtracting it
leaves a harmonic field on a smaller ball, controlled by the same
cost and $C(Ls)^{-3/2}\norm{w_m}_2$. The norm is at most
$(K Ls)^{1/2}$ by \eqref{K}, weak continuity and ball invariance.
Use top $t_*$ under \eqref{W}, and top zero under \eqref{T}.
Thus in its inner half
\[
 s|w_m|\le CK^{1/2}/L+C L^2 s^3\sup|\Om|.
\]
Under \eqref{W} choose $L=K^{18}$. Since $\rho_*\le K^8s$, adding
the swirl term of \eqref{splitg} gives
\[
 s|w(x_*,t_*)|\le CK^{1/2}/L+C L^2 K^{-65}
      +CK^9\delta^{1/3}<1/2,
\]
contrary to the lower bound $3/4$.

Under \eqref{T} choose $L=K^{14}$, $R=K^5$, $r'=Rs$. Then
$Ls\ll b/4$ and $Rs\ll d$. For $s^2\le-t\le(r')^2$ on $B_{r'}$
multiply the meridional bound by $R$ and add $CK R^2\delta^{1/3}$.
Since $(K Ls)^{1/2}$ above is a bound on slices of the larger
backward cylinder, it applies throughout this time range. The
exponents of $K$ are $-17/2,-47,11-200/3$, so $r'|w|\le K^{-5}$.
On this interval the cubic quantity of $v$ is bounded by
$2M s^{-1} D_e^2/(r')^2$. On the last interval $0<-t<s^2$ use
\eqref{T} and the energy bound on $B_{r'}$ directly, giving
$2MK/R$. In total
\[
 C_0(r')\le CK^{-15}+CMs^{37}/R^2+2MK/R<K^{-1}\le d_0,
\]
contradicting singularity. Both arguments give $D_e\ge 2^{-80k}$.
Since $\log(80k\log 2)\le C(1+M)^2$ under \eqref{T} and at
most $C(1+K)^2$ under \eqref{W}, taking the infimum over axes
proves \eqref{asym}, with $A=2$ possible under \eqref{T}.
Neither compactness of singular limits nor classification of
axisymmetric ancient solutions enters the proof.

\begin{cor}[A conditional single exponential]\label{single}
At every sufficiently small normalization scale, suppose that
for every tested axis and starting time a fixed positive
fraction of the dyadic lengths between $b$ and $a_0$ satisfy
\[
 \int_{t-\ell^2}^{t}\norm{(w^\rho)_-}_\infty\dd s
 \le C\ell\sqrt{\log(2+M)}
\]
on the working ball of \eqref{errforce}, for all $k$ above a
polynomial threshold. Under \eqref{W} use the projection of a
fixed first maximizer for each $k$. Choose lengths before sampling
any path. Then the bound in \eqref{asym} improves to
$\exp[-C(2+M)^{A'}]$, with constants depending also on the
fraction, threshold and drift constant.
\end{cor}
\begin{proof}
On the selected lengths the one-coordinate crossing probability is
at least $(2+M)^{-C'}$. The covariance bound $3$ persists on a
subset. Choose $k$ polynomially large to dominate both the required
logarithm of $K$ divided by this probability and the shell constraint
$k\gg K$. All subsequent estimates are unchanged. With the worst
constant threshold $cM$, reflection gives at most
$2\Phi(-cM/e)$ per unit logarithmic window, using its smallest
denominator and largest time. The union over polynomially many
windows has probability tending to zero. This explains the scope
of the Brownian argument.
\end{proof}

\section{What symmetry can be read from a slice?}\label{geometry}
We first prove the general assertion in Theorem~\ref{mainD}.
On the bounded sequence, Sobolev interpolation controls the $10/3$
norm. Section~\ref{interior} gives a subsequence converging strongly
in $L^3$ on inner cylinders to an unforced suitable solution. The
vanishing force gives the equation and convergence of scalar tests up
to the final slice, while the vanishing work gives suitability.
The distributional limit $a$ of the terminal slices coincides with
the local $L^2$ trace of this solution in the weak sense. Off its
relatively closed singular set $\Sigma$ of zero length,
Lemma~\ref{analytic} gives a real-analytic representative.

\begin{prop}\label{rigid}
Suppose $G$ is real analytic off a second relatively closed set $S$
of zero length in $B_{1/2}$. If $a=G$ on a set of positive volume,
then they agree throughout the common regular region. The same holds
if their smooth jets of all orders agree on a set of positive length
where smooth representatives exist. In particular, a rotation
symmetry of the terminal profile on a set of positive volume extends
to the ball.
\end{prop}
\begin{proof}
The complement of $S\cup\Sigma$ is path connected. From any point
of the complement, directions meeting the deleted set form a set of
zero area on the sphere by radial projection on countably many
annuli. Almost every intermediate point joins two prescribed points
by two segments avoiding the deleted set. The zero set of a nonzero
real-analytic scalar function on this domain has zero volume.
Indeed stratify by the first nonvanishing derivative order and a
direction from a countable dense set on which that derivative is
nonzero. Each stratum lies locally on a regular zero hypersurface of
the preceding directional derivative. A countable cover suffices.
Apply this to the components of the difference. For jets there is a
point outside the deleted set, and Taylor expansion starts equality
on an open ball. For a rotation $O$ use $G(y)=O^{-1}a(Oy)$ and
$S=O^{-1}\Sigma$.
\end{proof}

A nonzero profile vanishing on a positive-volume region, a junction
of incompatible analytic pieces with positive length of nonanalytic
points, or a smooth profile flat to all orders on a set of positive
length is therefore excluded. Vanishing merely on a surface does
not suffice. Even for a discretely self-similar profile one bad point
can generate only a countable orbit under the specified dilations.

\subsection{The singular set of an ancient limit}
Return to the unforced equation under \eqref{T} or \eqref{W}.
Every blow-up sequence at a singular point admits an ancient limit
with terminal slice $a$. The cubic lower bound at every fixed radius
makes its origin singular. By \eqref{mass} applied at every center,
its terminal singular set is exactly
\begin{equation}\label{detect}
 \left\{y:\liminf_{\lambda\downarrow0}
 \lambda^{-1}\int_{B_\lambda(y)}|a|^2>0\right\}.
\end{equation}
At regular points the expression is zero by local boundedness.
Consequently an axisymmetric slice forces every singular point onto
its axis, since a whole circle would contradict zero length.
Equality with the rotation average on an invariant ball suffices
by Proposition~\ref{rigid}, applied on successively larger balls.

\begin{prop}[Persistent off-axis concentration]\label{sat}
Fix $\gamma\in(0,1/2)$ and $\epsilon(r)\downarrow0$. Consider a
sequence of radii $r\downarrow0$ and axes $e=e(r)$. Suppose that
for each pair there is $|y|\le1/2$ with $\dist(y,\R e)\ge\gamma$
and
\begin{equation}\label{satcond}
 C_{ry}(\lambda r)\ge d_0\qquad
 \big(\epsilon(r)\le\lambda\le\gamma/4\big).
\end{equation}
Then along these pairs $r^{-1/2}\norm{(1-\Pi_e)b}_{L^2(B_r)}$
has positive lower limit. Along dyadic radii in the sequence the
lower bound of \eqref{window} holds with $(1-\Pi_e)P_i z(t)$
in place of $P_i z(t)$ for some fixed $J,\eta$. It is uniform over
all axes for which the stated condition holds.
\end{prop}
\begin{proof}
If the first defect tends to zero, pass to limits of axes and centers
and of the rescaled flows. Weak slice convergence suffices to pass
the averaging identity to the unit ball since the rotated test
functions depend continuously on the axis in smooth norms. The
slice is then axisymmetric everywhere. At each fixed
$0<\lambda<\gamma/4$, strong cubic convergence and convergence of
moving ball indicators imply the limit has cubic quantity at least
$d_0$ at $y$. Hence $y$ is an off-axis singularity, contradicting
\eqref{detect}. For the second assertion repeat the shrinking time
and expanding window contradiction of Section~\ref{nearest}. Radial
multipliers commute with rotations. All bands of the limiting rotation
defect vanish on the unit ball and hence globally by analyticity.
The polynomial ambiguity again vanishes by the $L^1$ growth bound.
The same contradiction and the same finite-band interpolation prove
the result for every $p$.
\end{proof}

The packing argument below uses a common limit and the finiteness of
the terminal singular set under \eqref{W} \cite[Theorem 1.2]{Ser}.
A related argument for separated points appears in the research
note \cite[Sections 1 and 5--6]{BRC}. We give a count on fixed
windows of dyadic indices. Under \eqref{W} the scales are sparse
even if separation from the axis is replaced by $\gamma\le|y|\le1/2$.
Let $\mathcal J$ contain
the dyadic indices for which that weaker condition and \eqref{satcond}
hold. There is an integer $N_0(M)$ such that for $2^{-d}/2<\gamma$
and every fixed $L$,
\[
 \limsup_{j\to\infty}\#(\mathcal J\cap[j,j+L])\le d N_0 .
\]
Indeed, on any ancient limit all unit cylinders have the same bounds.
Use \eqref{Ser} with a common $\eps$ on disjoint balls of the same
small radius about any finite collection of terminal singularities.
The global weak cubic bound bounds the number by
$N_0=\lceil CM^3\eps^{-4}\rceil$. If the displayed estimate fails,
choose $N_0+1$ offsets in one residue class modulo $d$, constant
along a subsequence of windows of length $L$. Dilate at their left
endpoints. The corresponding centers converge along a subsequence
in disjoint annuli of radii $[2^{-k}\gamma,2^{-k}/2]$ with $k$
the offset. The proof of Proposition~\ref{sat} gives $N_0+1$
distinct singularities. Tiling long intervals by fixed windows and
then sending the window length to infinity gives zero upper Banach
density.

A single singular point is compatible with an axisymmetric slice in
these tests. For example $(-y_2,y_1,0)/|y|^2$ is solenoidal, weak
cubic and has linear energy growth at zero. This is a slice test
only. To see why Proposition~\ref{zero} does not decide the issue,
write $V=u-\widetilde u$, $W=\om-\widetilde\om$ for a rotation
difference. Then
\[
 (\partial_t-\Delta+u\cdot\nabla)W
 = W\cdot\nabla u+\widetilde\om\cdot\nabla V-V\cdot\nabla\widetilde\om .
\]
The div--curl equations give no pointwise control of the extra terms
by $|W|+|\nabla W|$ in an exterior region. There, for
$H=y_1/|y|^3$ and any smooth $c$ with $c(0)=0$, the velocity
$c(t)\nabla H$ and pressure $-c'(t)H-|c(t)\nabla H|^2/2$ solve the
equations with zero terminal data. This exterior solution need not
extend across the interior. The bounded whole-space hypotheses of
Lei, Yang and Yuan \cite[Theorem 1.1]{LYY} are unavailable at the
singular time.

\section{The corrected inlet and the cost of reaching it}\label{inlet}
Theorem~\ref{mainD} tests whether a given trace can be reached
from the past. On a bounded sequence of scales, vanishing rescaled
force gives
the unforced equation and convergence of slices. Vanishing work
passes the local energy inequality in Lemma~\ref{slices}. Off a set of
zero length, Lemma~\ref{analytic} gives the analytic traces to
which Proposition~\ref{rigid} applies. The corrected
inlet of \cite[Section 7.4]{BCL} retains an entire segment of flat
points in the limit. This obstructs arrival from such a past.
The forward problem of \cite{BCL} starts with this inlet.
Appendix~\ref{forward} studies that direction of evolution.

\subsection{A discrete dilation}
Let $a$ be a nonzero field smooth off zero, satisfying
$a(\lambda x)=\lambda^{-1}a(x)$, $\lambda>1$. Suppose the terminal
data locally equal $a+d$ with $d\in L^\ell$, $\ell>3$.
On any bounded sequence write $r_j=\lambda^{n_j}\theta_j$ with
$1\le\theta_j<\lambda$. Pass to $\theta_j\to\theta$. The principal
part is dominated on the unit ball by $C/|y|$ and converges in $L^2$
to $\theta a(\theta y)$. The scaled remainder has $L^2$ norm
$O(r_j^{1-3/\ell})$. If $a$ is flat to all orders on a ray from
the origin, the limit is flat on a positive-length segment.
Proposition~\ref{rigid} with the zero template forces it to vanish
on the ball. Continuity away from zero and discrete dilation then
force $a=0$, a contradiction.

For the particular field in \cite{BCL}, the inlet used here includes
the adjustment in Section 7.4, p.~34. Let $q_0=R\log(\rho/R)$,
$\eta=Rz/\rho$, $\epsilon=1/R$. In the inlet coordinates before
the viscosity normalization the corrected stream function gives
\begin{align*}
 a^\rho&=-R\rho^{-1}\partial_\eta\psi_{\rm in},\\
 a^z&=R\rho^{-1}\{\partial_{q_0}\psi_{\rm in}
          +\epsilon(\psi_{\rm in}-\eta\partial_\eta\psi_{\rm in})\}.
\end{align*}
The raw stream is the Gaussian train of \cite[Section 3]{BCL}.
For the adjustment use Section 7.3, p.~32 of that work. After
periodizing the exterior quadrupole, the cosecant-squared formula
there gives exponential transverse decay of the stream and each
fixed derivative. The smooth core and the Gaussian remainder
retain this decay after periodization. Thus the following estimate
applies to the adjusted inlet as well. At fixed $z_0\ne0$ and
$|z-z_0|<|z_0|/2$ we have $|\eta|\gtrsim_{z_0}\rho^{-1}$.
Each radial derivative introduces at most a reciprocal radius and
a factor of $\eta$, and each axial derivative costs $R/\rho$.
Derivatives of cylindrical unit vectors cost another reciprocal
radius per derivative. Arbitrary fixed polynomial decay in $\eta$
therefore gives $|\partial^j a|\le C_{j,L,z_0}\rho^L$ for each
fixed $j,L$. Even flatness in value together with off-origin
smoothness suffices by Taylor's formula. Nonvanishing is established
in \cite[Section 7.4, p.~34]{BCL} using the size bound (7.24).
The dilation $a(y)\mapsto\nu^{-1/2}a(\sqrt\nu y)$
in \cite[Section 19]{BCL} preserves flatness. The argument applies
unchanged after rotation and translation or with smooth contributions
from other separated centers. The decisive property is flatness
of the corrected field along the axis.

\subsection{Pressure gauges and vanishing work}
A sufficient condition for vanishing force and work on a bounded
sequence is
\begin{equation}\label{forcing}
 f\in L^p_tL^q_x,\qquad 6/5\le q\le\infty,\quad
 1\le p\le\infty,\quad 2/p+3/q\le3 .
\end{equation}
The rescaled norm costs $r^{3-2/p-3/q}$ times the original local
norm. At equality $p<\infty$ and absolute continuity applies.
For $q\ge2$ pair with $L^\infty_t L^2_x$ on the unit ball.
For $6/5\le q<2$ use $L^a_t L^{q'}_x$ by interpolation with
$2/a=3/q-3/2$. Indeed $2/p+2/a\le3/2<2$, so $a\ge p'$.
Under \eqref{T} one may include
$1<q<6/5$ by pairing with $M/\sqrt{-s}$ since then $p>2$.

Under either velocity bound these force hypotheses also supply
bounded scales locally for past solutions smooth before zero, with
the stated energy and pressure integrability. We give the gauge
argument to account for forces with little time integrability.
Localize $f$ on a larger ball and use the whole-space Helmholtz
decomposition $F+\nabla\pi$. Strong Riesz estimates give the same
norm bound for $F$ for $1<q<\infty$. For $q=\infty$ take a sufficiently
large finite exponent on the fixed support, still satisfying
$2/p+3/q\le3$. The potential $\pi$ is locally integrable by
the locally integrable kernel of order $-2$.
Write $p-\pi=p_l+H$ with $p_l$ from \eqref{loc}. Interior harmonic
estimates bound $\nabla H$ locally in $L^1_t C^j_x$ for every fixed
$j$. Rewrite the equation with pressure $p_l$ and force
$F-\nabla H$. The energy test transforms by the same integration by
parts, first on earlier strips. The scaled harmonic gradient costs
at most $r\int_{-r^2}^0\norm{\nabla H}_\infty\dd t$ in $L^1_tL^\infty_x$.

Estimate \eqref{press} holds for $p_l$ and \eqref{lei} gains a
constant times the scaled absolute work. This is at most
$o(1)(A+E)^{1/2}$ by the preceding pairing, plus $o(1)M$ in the
additional temporal range. Absorb by Young's inequality in the
recursion of Lemma~\ref{controls}. This gives uniform scale bounds
in the rewritten gauge and vanishing work. In particular smooth
forces under either velocity hypothesis cannot reach the inlet.
For a smooth force in the original gauge any such past reaching the
inlet would require $A(r)+E(r)+P(r)\to\infty$, since even one bounded
subsequence is excluded.

The scaling line $2/p+3/q=3$ also occurs in the force-space density
and stability problem of D\'iaz Palencia \cite[Theorem 1.2]{DP},
whose density assertion uses a compact breakdown example.
For singular solutions with $L^p_t L^2_x$ forcing below $p=4/3$
see Galdi and Gazzola \cite[Theorems 2.2--2.3]{GG}. Here the
trace is fixed, and the lower bound tests the force on each
backward cylinder.

\subsection{A sharp local force cost}
For \eqref{forcecost} assume \eqref{W} and locally solenoidal force
in $L^1_tL^2_x$. Suppose a sequence makes the normalized integral
tend to zero. Split the pressure into $p_l$ and a harmonic part $H$
on a fixed smaller ball. Since the force is solenoidal there,
keep the original local force and subtract $\nabla H$ from it.
In the energy inequality this is integration by parts against the
pressure flux, justified by $\nabla H\in L^{3/2}_t L^\infty_x$
locally and the energy bound. On the unit cylinder $v_j$ is
uniformly weak cubic on slices, $p_{l,j}$ uniformly weak $3/2$
and the rewritten force tends to zero in $L^1_t L^2_x$. Put
$Y(s)=\iint_{Q_s}|\nabla v_j|^2$. For $1/2\le s<S<1$ the energy
test gives
\[
 Y(s)\le C(S-s)^{-2}(1+\sqrt{Y(S)})+o(1)
 \le 2^{-6}Y(S)+C'(S-s)^{-4}.
\]
Indeed pair $|v_j|^2,p_{l,j}$ in $L^\infty_t L^{6/5}_x$ with
$L^2_tL^6_x$ from ball Sobolev, and use $L^\infty_t L^2_x$ for work.
Halving the remaining distance to one gives a geometric series of
ratio $1/4$. The last term tends to zero for each fixed $j$ by
finite energy. Hence every fixed smaller cylinder has uniform
dissipation. Split $p_{l,j}$ again there into a local double Riesz
transform, in $L^{5/3}$ by energy, and a harmonic remainder bounded
on smaller balls by the uniform $L^{6/5}$ pressure bound and local
stress bound in that norm. Compactness and the flatness argument
now give the same contradiction on a smaller cylinder. This proves
\eqref{forcecost} and completes Theorem~\ref{mainD}.

\subsection{A matching path with the force switched off}
Work on $\R^3$ or the unit flat torus. For a solenoidal inlet as above
let
\[
 A(x)=-\int_0^1 t\,x\times a(tx)\dd t,\qquad
 b_0=\curl(\chi A)
\]
with a compact radial cutoff in a coordinate ball. The potential is
bounded. The curl of the integrand including the sign is
$\partial_t(t^2a(tx))$. The lower endpoint vanishes and the small
sphere boundary term is $O(r^2)$, so $\curl A=a$ distributionally.
The difference $b_0-\chi a$ is smooth on an outer annulus.
Take $b$ to be the sum of $k$ separated translated or rotated copies
in disjoint balls plus a smooth solenoidal field, Schwartz in full
space. Then $b\in L^2_\sigma\cap\wk3$. For $t<0$ on a fixed finite
past interval define
\begin{equation}\label{path}
 u^-(t)=e^{-t\Delta}b,\qquad
 f=\mathbb P\diver(u^-\otimes u^-)-2\Delta u^- ,
 \qquad f|_{t\ge0}=0 .
\end{equation}
Here $\mathbb P$ denotes Leray projection. The sign follows from
$\partial_t u^-=-\Delta u^-$. At distance $\rho$ from the nearest
center, on bounded sets,
$|\partial^i u^-|\lesssim(\sqrt{-t}+\rho)^{-1-i}$ for $0\le i\le2$.
Within twice the heat length rescale the convolution against
$|x|^{-1}$. Farther out move derivatives onto data cut off within
$\rho/2$ of the evaluation point and bound the rest by the Gaussian
tail. Periodic distant images stay bounded, and in full space the
large-distance tail decreases rapidly. Thus \eqref{W} holds.
Integrating $(\sqrt{-t}+\rho)^{-3q}\rho^2$ and applying the strong
projection bound yields
\[
 \norm{f(t)}_q\lesssim_q |t|^{-(3-3/q)/2},\qquad 1<q<\infty .
\]
Consequently, for $1<q<\infty$, $f\in L^p_tL^q_x$ when
$p\ge1$ and $2/p+3/q>3$, with weak time membership at equality
when $p\ge1$. For $q=2$ the cost on the last
$r^2$ interval is $O(\sqrt r)$, matching \eqref{forcecost}.
Heat energy and $\norm{u^-}_4^4\lesssim|t|^{-1/2}$ give
$f\in L^2_t H^{-1}_x$ as well. A time cutoff equal to zero initially
and one near zero gives zero initial data after recomputing the
force. This past is smooth on the open interval. Its strong trace
and $L^1_tL^2_x$ forcing extend energy equality to the join. Adding
the forward energy inequality gives the Leray--Hopf inequality
across zero, without a time atom in the equation.

Cao-Labora and Chen \cite[Main Theorem and Remark 3.14.1]{forced}
produce a one-parameter family with a common smooth, compactly
supported force. In \eqref{path} the trace is prescribed and the
force is switched off at the join. The bound \eqref{forcecost}
measures the necessary cost on the preceding interval.

\appendix
\section{Forward solutions with a prescribed trace}\label{forward}
We describe which forward solutions may be attached to the same
past. Let $D=\R^3$ or $\R^3/\Z^3$, let $a$ be solenoidal and
$|a(x)|\lesssim |x|^{-1}$, and assume a forward whole-space mild
solution of the form
\begin{equation}\label{period}
 V(h)=e^{h\Delta}a+\mathcal B(V,V)(h)
     =h^{-1/2}B(\log h,\,\cdot\,/\sqrt h),\quad h>0,
\end{equation}
where $B\in C_{\rm per}(\R;L^4)$ has period $P$. The bilinear term on $D$ is
\[
 \mathcal B_D(f,g)(h)=\int_0^h K_D(h-r)*(f\otimes g)(r)\dd r,
 \qquad K_D(h)=-e^{h\Delta_D}\mathbb P_D\diver .
\]
For each of $k$ distinct centers place a translated, possibly rotated
copy of $a$ with a cutoff $\chi_i$ in a disjoint ball. Assume
$b\in L^2_\sigma(D)$ and $b-\sum_i\chi_i a_i\in L^q(D)$ for some
$3<q<4$. Let $V_i$ be the matching forward copies, restricted on
the torus to the respective centered fundamental cells. Define
\[
 Y_\beta=\left\{f\in C((0,h_0];L^4(D)):
 \norm f_{Y_\beta}=\sup_{0<h\le h_0} h^{1/8-\beta}\norm{f(h)}_4
 <\infty\right\}.
\]

\begin{main}[Forward alternatives]\label{mainE}
Let $M_B$ be the whole-space linearized period map defined below on
$X=L^2\cap L^4$ and $m$ the real dimension of its generalized
spectral space outside the unit circle. Then $m$ is finite.
For small positive $\beta$ and sufficiently small $h_0=e^{-jP}$,
the mild solutions with trace $b$ near $\sum_i V_i$ in the affine
space $\sum_i V_i+Y_\beta$ locally form a $km$-dimensional
embedded real-analytic manifold. Distinct members define distinct
Leray--Hopf solution germs. For the background of \cite[Proposition 2.1 and
(19.1)]{BCL} one has $m\ge1$.

For a single discretely self-similar inlet with
$\sup_{\lambda>0}\lambda|\{|a|>\lambda\}|^{1/3}\le10^{-8}$ there
exists a unique profile of class \eqref{period} for that inlet,
and all Leray--Hopf solutions starting at the corresponding $b$
coincide on a common right neighborhood of zero.
\end{main}

The unstable subspace construction goes back to the spectral
approach of Jia and \v Sver\'ak \cite{JS}. For self-similar flows,
Hou, Wang and Yang \cite[Section 2.2, (2.29)--(2.35)]{HWY} and
Ionescu, Jia and Palasek \cite[Section 3, (3.32)--(3.40)]{IJP}
already use the unstable coordinates in weighted spaces.
The periodic splitting and a prescribed growing mode are central
to \cite[Section 19]{BCL}.

Goel \cite[version 5, Section 7 and Corollary 7.1]{Goel} gives
independent amplitudes at several prescribed centers where the
background has bounded local mean square, and obtains infinite
Hausdorff dimension for prevalent data. His second construction
\cite[Propositions 2.1 and 3.1]{Goel2} treats deformations of the
inlet in \cite{BCL} on both domains, including zero noise.
Here the remainder in $L^q$ can be unbounded at a prescribed center.
The conclusion of Theorem~\ref{mainE} is local exhaustion in
$\sum_i V_i+Y_\beta$, with dimension determined by the full
unstable space.

\subsection{Kernel bounds and spatial tails}
Each component of the whole-space kernel is a signed sum of a first
derivative of the heat kernel $G_h$ and an integral of third
derivatives from $h$ to infinity. Differentiating the Gaussian and
splitting at $|x|^2$ gives
\[
 |K(h,x)|\lesssim(\sqrt h+|x|)^{-4},\qquad
 \norm{K(h)}_l\lesssim_l h^{-2+3/(2l)}.
\]
The torus kernel is its absolutely convergent periodization with zero
Fourier mode zero. Distant images are bounded by the summable lattice
tail of order four, uniformly for $h\le1$. Young's inequality from
$L^2$ to $L^2,L^4$ costs $h^{-1/2},h^{-7/8}$ respectively. With
$\beta=\beta_1+\beta_2$, $\beta_i\ge0$,
\begin{equation}\label{young}
 \norm{\mathcal B_D(f,g)(h)}_l
 \lesssim h^{\beta-1/2+3/(2l)}
 \norm f_{Y_{\beta_1}}\norm g_{Y_{\beta_2}},\qquad l=2,4,
\end{equation}
by integrating $(h-r)^{-a_l}r^{-1/4+\beta}$ with $a_2=1/2$,
$a_4=7/8$. Both singularities are integrable and truncation proves
positive-time continuity.

The rescaled phases in \eqref{period} form a compact set in $L^4$.
Consequently
\[
 T(R)=\sup_{h\le1}h^{1/8}\norm{\ind_{|x|>R\sqrt h}V(h)}_4
 \longrightarrow 0 \qquad(R\to\infty).
\]
The heat term is bounded by $C/(|x|+\sqrt h)$ by a
Gaussian split. In the bilinear term the two factors outside
$R\sqrt h/2$ are estimated by $T(R/2)$ since $r\le h$. The remaining
source is separated from the output by $R\sqrt h/2$, costing
$C(R\sqrt h)^{-7/4}$ in kernel $L^{4/3}$. Multiply by
$h^{1/8}\int_0^h r^{-1/4}\dd r$. This gives
\[
 T(R)\le C R^{-1/4}+C T(R/2)^2 .
\]
For large $R$ absorb one factor into $1/2$ and iterate. Thus
$T(R)\lesssim R^{-1/4}$ and the $L^4$ norm beyond any fixed
positive distance from the center is uniformly bounded.

\subsection{The linearized period map}
Put $J_h f(y)=\sqrt h f(\sqrt h y)$, so that
$\norm{J_h f}_l=h^{1/2-3/(2l)}\norm f_l$. In similarity time define
\begin{align*}
 S(t)f(y)&=e^{t/2}(e^{(e^t-1)\Delta}f)(e^{t/2}y),\\
 C(s)w&=-\mathbb P\diver(B(s)\otimes w+w\otimes B(s)),\\
 E(s,r)f&=S(s-r)f+
    \int_r^s S(s-z)C(z)E(z,r)f\dd z,\qquad M_B=E(P,0).
\end{align*}
These formulas follow by setting physical time equal to $e^s$.
In the integral the two fields and derivative contribute $e^{-3z/2}$
and the time differential contributes $e^z$. The free map on $X$,
with the sum norm, is strongly continuous. For $t\ge1$ its norm
is $O(e^{-t/4})$ since the fourth norm uses
$e^{t/8}(e^t-1)^{-3/8}$. For $0<t\le1$,
$\norm{S(t)C(z)w}_X\le C_B t^{-7/8}\norm w_4$ by the kernel
bounds. A time step of length $\delta$ with $8 C_B\delta^{1/8}<1/2$
gives contraction in continuous $X$ paths. Concatenation gives
periodicity of the evolution coefficients, the composition law and
bounded evolution on intervals of bounded length. A source $C(z)g(z)$
with continuous $L^4$ input has zero-initial response bounded in
$C X$ on a period by $C_P\sup\norm g_4$.

The difference $M_B-S(P)$ is compact. For fixed positive $t$,
approximate $B(z)$ in $L^4$ by compact smooth fields. The products
with the unit ball of $X$ then have bounded $L^2$ norm and fixed
compact support. Convolution gives uniformly small tails and uniform
translation continuity in both $L^2$ and $L^4$, using the corresponding
$L^1,L^{4/3}$ kernel estimates and their translation continuity.
The compactness criterion of Fr\'echet and Kolmogorov applies.
Discarding $P-z<\delta$ in the period integral costs
$O(\delta^{1/8})$. On the rest $S(P-z)C(z)$ varies continuously in
operator norm. Indeed compact phase approximation is uniform, and
for bounded source and output locations the positive-time kernel
and dilation are continuous with uniform tail control. Approximate
these operators by step functions, putting each compact operator
outside the corresponding integral of $E(z,0)$. Each such integral
is bounded. Norm closure proves compactness.

By the spectral radius formula and analytic Fredholm theory outside
$|\mu|\le e^{-P/4}$, the remaining spectrum is discrete with finite
algebraic multiplicity, accumulating only at the disk. In fact
$\mu-M_B$ factors there into $\mu-S(P)$ and identity minus a compact
analytic family, invertible for large $\mu$. Write $\Pi_+$ for the
Riesz projection onto $|\mu|>1$, $E_+$ for its real range,
$\Pi_-=I-\Pi_+$, and $M_\pm$ for the restrictions. Conjugate roots
are counted together. Choose
\[
 0<\beta<\min\{1/8,\gamma_q\},\quad \gamma_q=(1-3/q)/2,\qquad
 e^{\beta P}<\min_{|\mu|>1}|\mu|,
\]
with empty minimum infinity. Then
$\norm{M_-^j}\le C a_-^j$, $\norm{M_+^{-j}}\le C a_+^{-j}$,
where $a_-<e^{\beta P}<a_+$, $j\ge0$. Only the finite-dimensional
restriction is inverted.

Let $Lf=\mathcal B(V,f)+\mathcal B(f,V)$. On the whole space
\begin{equation}\label{iso}
 f\longmapsto ((I-L)f,\Lambda f),\qquad
 \Lambda f=h_0^{-\beta}\Pi_+ J_{h_0}((Lf)(h_0))
\end{equation}
is a uniform isomorphism $Y_\beta\to Y_\beta\times E_+$ for
$h_0=e^{-jP}$. Given $(g,c)$, put $f=g+v$, $w=J_h v(h)$.
The equation for $w$ has additional source $C(s)J_hg(h)$.
At $s_n=\log h_0+nP$, $n\le0$, let $F_j$ denote the zero-initial
response on $[s_j,s_{j+1}]$. Then
$w_{j+1}=M_B w_j+F_j$, $\norm{F_j}_X\le C e^{\beta s_j}\norm g_{Y_\beta}$.
The unique weighted sequence with $\Pi_+w_0=h_0^\beta c$ is
\begin{align*}
 \Pi_-w_n&=\sum_{j=-\infty}^{n-1}M_-^{n-1-j}\Pi_-F_j,\\
 \Pi_+w_n&=M_+^{n}h_0^\beta c-
       \sum_{j=n}^{-1}M_+^{n-1-j}\Pi_+F_j .
\end{align*}
The geometric ratios are $a_-e^{-\beta P}$ and $e^{\beta P}/a_+$.
A weighted homogeneous minus component vanishes by letting its
starting index tend to $-\infty$. The other component is fixed at
zero index. Restore intermediate times using the evolution estimates.
The free term from similarity time $-\infty$ disappears by the decay
of $S$, giving $v=L(v+g)$. Conversely \eqref{young} gives the
weighted $X$ bound for $v=Lf$ and the same recurrence. This proves
\eqref{iso} without a divergence constraint on the intermediate space.

\subsection{Restriction and separation of centers}
For a centered torus cell let $R_D$ be restriction, $E_D$ zero
extension, and $L_D$ the periodic linearization about $R_D V$.
Then
\[
 \norm{E_D L_D R_D-L}_{Y_\beta\to Y_\beta}\lesssim h_0^{1/8}.
\]
Outside radius $1/8$ the uniform fourth norm of $V$ saves a factor
$r^{1/8}$ in \eqref{young}. Inside that radius the source is
separated from the exterior and from nonzero periodic images.
The exterior kernel has bounded $L^{4/3}$ norm there and the image
sum is bounded by the lattice tail. This costs at most
$C h^{1/8-\beta}\int_0^h r^{-1/4+\beta}\dd r=O(h^{7/8})$ in the
weighted norm. Perturb the first component of \eqref{iso} by this
operator difference, keeping $\Lambda$ unchanged. Neumann inversion
is uniform. For first input $E_Dg$ the solution equals its own
restriction followed by zero extension, by its equation. Thus
$\mathcal J_D=(I-L_D,\Lambda E_D)$ is the desired isomorphism on
the torus. On $\R^3$ the restriction and extension are identities.

Denote the individual isomorphisms by $\mathcal J_i=(I-L_i,\Lambda_i)$.
For $i\ne j$ we have
\begin{equation}\label{cross}
 \norm{L_i L_j}+\norm{\Lambda_i L_j}\lesssim h_0^{1/8}.
\end{equation}
Indeed $L_j f$ at a fixed distance from center $j$ gains $h_0^{1/8}$
in $Y_\beta$, splitting into an exterior background with bounded
fourth norm and a separated kernel as above. Near center $i$ use
this gain, and outside use the tail of $V_i$. For the second term
apply the same split in the whole-space $L$ in $\Lambda$ after
zero extension in the $i$ cell. The $L^2,L^4$ costs
$h^{-1/2},h^{-7/8}$ in the integrals yield the same gain after
$J_{h_0}$ by \eqref{young}.

Set $A_i g=\mathcal J_i^{-1}(g,0)-g$ and
$B_i c=\mathcal J_i^{-1}(0,c)$. Then
$A_i=L_i\mathcal J_i^{-1}(\cdot,0)$ and
$A_i g=\mathcal J_i^{-1}(L_i g,-\Lambda_i g)$, so
$\norm{A_i A_j}=O(h_0^{1/8})$ by \eqref{cross}. Solving
$(I-\sum L_i)f=g$, $\Lambda_i f=c_i$ is equivalent to
\[
 f=g+\sum_i u_i,\qquad
 u_i=A_i\Big(g+\sum_{j\ne i}u_j\Big)+B_i c_i .
\]
In either direction the individual isomorphisms give $u_i=L_i f$.
The off-diagonal matrix $\mathcal R_{ij}=A_i$ for $j\ne i$, zero
on the diagonal, has $\norm{\mathcal R^2}=O_k(h_0^{1/8})$.
Hence $(I+\mathcal R)(I-\mathcal R^2)^{-1}$ gives the uniform
inverse. Call the resulting multi-center isomorphism $\mathcal J$.

For $W=\sum_i V_i$, put
$g_D=e^{h\Delta_D}b-W+\mathcal B_D(W,W)$. The free remainder gains
$h^{\gamma_q}$ after multiplication by $h^{1/8}$ by the heat
estimate $q\to4$. Removed tails of $a_i$ are in $L^4$ and the heat
images of the compact inlets have positive separation. Diagonal
bilinear errors have the preceding restriction gain. Each cross term
has one exterior factor at every source point, hence costs
$O(h_0^{1/8-\beta})$ in $Y_\beta$. Thus
$\norm{g_D}_{Y_\beta}\lesssim_k h_0^{\gamma_q-\beta}$.
The remaining equation is
\[
 w=\mathcal J^{-1}(g_D+\mathcal B_D(w,w),c),\qquad u=W+w .
\]
By \eqref{young} the bilinear norm here costs $O(h_0^\beta)$.
Fix a small ball and then take $h_0,|c|$ small for strict contraction.
The analytic implicit function theorem applies because the derivative
of the right side has norm below $1/2$ after shrinking. Recovery of
$c$ by the $\Lambda_i$ gives an embedding and local exhaustion.
Indeed the operators $\Lambda_i$ are uniformly bounded, so every
solution in a sufficiently small ball about $W$ has parameters in
the contraction range and equals the unique fixed point for them.
The point $c=0$ lies in this ball for small $h_0$ by the bound
on $g_D$.

The mild equation imposes divergence freedom. Its quadratic stress
is in $L^2_hL^2_x$ since $\norm u_4=O(h^{-1/8})$. Heat energy
estimates give $C_h L^2\cap L^2_h H^1$ for the Duhamel term with
zero trace, by testing smooth approximations and passing in these
norms. The free part converges strongly to $b$. On positive
intervals the usual difference estimate with bounded fourth norms
gives uniqueness forwards by Gronwall, so distinct parameters give
distinct germs. Energy equality follows by the local mollification
argument, now globally with integrable fourth power, and passes to
zero. A global Leray--Hopf extension can be attached at a positive
regular time.

For \cite[Proposition 2.1, (2.1)--(2.4) and Section 19]{BCL} use
the viscosity normalization simultaneously on trace, background and
mode. The background is the heat profile plus a periodic $H^2$
correction. The heat profile has uniform decay $O(\la y\ra^{-1})$
and continuity into $L^4$ by dominated convergence. The physical
correction has $L^2$ norm $O(h^{1/4})$. Starting the heat formula
at positive time and sending that time to zero removes its free
contribution. The integral converges by \eqref{young}, giving
\eqref{period}. The weak mode in (2.3) of \cite{BCL} is promoted
there to a continuous periodic $H^2$ field with strictly positive
minimum $L^2$ norm by (19.1), p.~74. In particular $b_*(0)\in
X\setminus\{0\}$. The evolution of $e^{\sigma s}b_*(s)$ agrees
with ours by uniqueness in $C X$ on each finite strip. Hence
$M_B b_*(0)=e^{\sigma P}b_*(0)$ with $0<\sigma<1/4$ and
$1\le m<\infty$. No simplicity of the
unstable spectrum is required.

\subsection{A small inlet and unrestricted energy competitors}
For small critical data and tails see Bradshaw and Tsai
\cite[Theorems 1.6--1.7]{BT} and Barker and Seregin
\cite[Proposition 1.8]{BS}. Barker \cite[Proposition 1.6]{Barker}
gives whole-space weak--strong uniqueness for Leray--Hopf competitors
against a comparison flow small in $L^{8,\infty}_tL^{4,\infty}_x$.
We record one explicit sufficient constant for both domains.

Write $A=\norm a_{3,\infty}\le10^{-8}$ using the distribution
definition. If $A=0$ the free term vanishes. Otherwise split at
height $A$ at heat time one. Layer integration gives fourth power
at most $4A^4$ for the low part and squared norm at most $3A^2$
for the high part. Since $\norm{G_1}_{4/3}\le1$, scaling gives
$\norm{e^{h\Delta}a}_{Y_0}\le4A$ on the entire positive axis.

An explicit whole-space tensor kernel bound is
$\norm{|K(h)|}_{4/3}\le1000 h^{-7/8}$, with absolute component sum.
Indeed a coordinate under $G_1$ has second and sixth moments $2,120$.
First and third Gaussian derivatives in modulus are bounded by
$|x_i|G_1/2$ and
$(|x_i x_j x_k|/8+(|x_i|+|x_j|+|x_k|)/4)G_1$.
By $\norm{P G_1}_{4/3}\le\norm P_{L^2(G_1\dd x)}$ and H\"older,
the respective costs are below $1,3$. Integrating third derivatives
of size $3h^{-15/8}$ gives $24 h^{-7/8}/7$. Thus the component sum
costs at most $27(1+24/7)<1000$. Splitting at $1/2$ gives
$\int_0^1(1-r)^{-7/8}r^{-1/4}\dd r<20$. The bilinear constant
$20000$ suffices for contraction on the $Y_0$ ball of radius $8A$.
Dilation invariance and uniqueness in that ball give the prescribed
discrete self-similarity.

For a difference $w$ from the comparison flow $v$, put $E=\norm w_2^2$
and $D_1^2=\norm{\nabla w}_2^2+E$, dropping $E$ in full space.
We can use $\norm w_4\le128\norm w_2^{1/4}D_1^{3/4}$.
Indeed integrating on the three coordinate lines and using
Cauchy--Schwarz twice gives
$\norm f_{3/2}\le\prod_i\norm{\partial_i f}_1^{1/3}$.
Apply this to $|w|^4$ to get $\norm w_6\le4\norm{\nabla w}_2$.
On the unit torus multiply the periodic extension by the product
of linear tent cutoffs supported on $[-1,2]^3$, one on the unit
cube. The gradient bound $\sqrt3$ and $27$ cells give a constant
below $128$ after interpolation. Relative energy and Young's
inequality with weights $7/8,1/8$ give
\begin{equation}\label{relative}
 E'+2\norm{\nabla w}_2^2\le
 2\norm v_4\norm w_4\norm{\nabla w}_2
 \le\tfrac74D_1^2+\tfrac14(128\norm v_4)^8 E .
\end{equation}
For two profiles of class \eqref{period} their difference has
$E(h)=O(\sqrt h)$ by \eqref{young}. Testing this difference is
valid by the square integrability in space-time of the difference
stress and heat energy estimates. Use the small solution as $v$.
The growth factor from $h'$ to $h$ is at most $(h/h')^\eta$ with
$\eta=(1024A)^8/4<1/2$. Let $h'\downarrow0$ to obtain uniqueness
among all profiles. The linearized estimate is identical for
solenoidal perturbations. In similarity coordinates it gives
$r(M_B)\le e^{P(-1/4+\eta/2)}$. Indeed any eigenvector for
$|\mu|>e^{-P/4}$ is solenoidal since $\mu^j f-S(jP)f$ is solenoidal
and division by $\mu^j$ gives the claim by passage to the limit.
Compact perturbation accounts for all spectrum outside this disk.

For a single truncated inlet the constructed finite-energy comparison
flow satisfies $h^{1/8}\norm{v(h)}_4\le10^{-5}$ after shrinking time.
We need a rate for every Leray--Hopf competitor $U$. Since $b$ is
weak cubic by the assumption on the remainder and interpolation with
$L^2$, set
\[
 b_l=\mathbb P_D(b\ind_{|b|\le H^{-1/2}}),\qquad z=e^{h\Delta_D}b_l .
\]
Truncation and boundedness of the projection on $L^2,L^4$ yield
$\norm{b-b_l}_2^2\lesssim_b\sqrt H$ and
$\sup\norm z_4^4\lesssim_b H^{-1/2}$. For $U-z$ use \eqref{relative}
with additional cost
$\frac14\norm{\nabla(U-z)}_2^2+4\norm z_4^4$ from the heat
comparison. This follows by testing the weak equation against the
smooth comparison, subtracting cross terms in the energy inequality
and passing from heat-regularized $b_l$ by $L^2\cap L^4$ convergence.
Here $7D_1^2/4$ and the extra quarter of the gradient square
exhaust the gradient dissipation. What remains on the torus is a
multiple of $E$, with no need to absorb another gradient term.
The integrated inequality holds from zero by the strong initial
trace. Its Gronwall exponent is bounded by
$C\int_0^H(1+\norm z_4^8)\le C_b$ and the integrated source is
$O_b(\sqrt H)$. Heat contraction gives
\[
 \norm{U(H)-e^{H\Delta_D}b}_2^2\lesssim_b\sqrt H.
\]
The comparison flow has the same rate. From almost every $h'>0$
apply \eqref{relative} to the difference from $v$, which is a
regular comparison on positive time intervals. Then
\[
 E(h)\lesssim_b e^{2h}(h/h')^{(128\cdot10^{-5})^8/4}\sqrt{h'} .
\]
Letting $h'\downarrow0$ proves uniqueness for all energy competitors,
and completes Theorem~\ref{mainE}.

\section*{Open problems}
Does the final velocity at an isolated singularity retain a positive
rotation defect in a bounded frequency window? On backward cylinders,
can one obtain a single exponential lower bound in
Theorem~\ref{mainB} under its stated hypotheses, dispensing with the
drift condition of Corollary~\ref{single}? Finally, can a smoothly
forced past reach the corrected inlet with $A(r)+E(r)+P(r)$
tending to infinity as $r\downarrow0$?

\section*{Authorship and verification}
AI systems wrote the manuscript. Haozun Huang understood parts of
the argument and helped choose the overall research direction.
Multiple AI agents reviewed successive drafts, and scripts checked
selected calculations.

\end{document}